\documentclass[11pt]{article}
\usepackage[a4paper,left=25mm,right=25mm,top=2cm,bottom=2cm]{geometry}
\usepackage{lmodern}
\usepackage{xcolor,microtype,mathtools,amssymb,amsthm}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!55!black,
  citecolor=blue,urlcolor=blue,
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=2,
  pdfpagemode=UseOutlines,
  unicode=true,
 backref=page
 ]{hyperref}
\renewcommand*{\backrefalt}[4]{\ifnum#1>0\relax\space\textup{\bfseries\small\fbox{cite: #2}}\fi}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}

\newcommand{\e}{\mathrm e}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\HH}{\mathbb H^n}
\newcommand{\D}{\mathcal D}
\newcommand{\B}{\mathcal B}
\newcommand{\M}{\mathcal M}
\newcommand{\A}{\mathcal A}
\newcommand{\Om}{\Omega}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\wt}{L^{1,\infty}}
\newcommand{\pv}{\operatorname{p.v.}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dil}{\mathfrak d}
\newcommand{\scal}[2]{\langle #1,#2\rangle}
\newcommand{\Nmax}{\mathcal N}
\newcommand{\Tmax}{\mathcal T}
\newcommand{\I}{\mathcal I}
\newcommand{\EE}{\mathbb E}
\newcommand{\ang}{\mathbb S^{d-1}}
\newcommand{\id}{\mathrm{Id}}
\DeclareMathOperator{\sgn}{sgn}
\hypersetup{pdftitle={Sharp endpoint estimates for horizontal singular integrals on the Heisenberg group},
 pdfauthor={Sheng-Chen Mao, Sibei Yang and Ye Zhang},pdfsubject={Harmonic analysis on the Heisenberg group}}
\title{\Large\bfseries Sharp endpoint estimates for horizontal singular integrals\\on the Heisenberg group}
\author{Sheng-Chen Mao \and Ye Zhang}
\date{}
\begin{document}
\maketitle

\pdfbookmark[1]{Abstract}{abst}
\noindent\textbf{Abstract}. We establish the sharp weak $L\log\log L$ estimate for horizontal singular integrals on the Heisenberg group, their maximal truncations, and the maximal operator associated with horizontal disks. For the singular integral, the estimate holds for every smooth angular kernel of mean zero and is optimal whenever the kernel is nonzero. In particular, restricted weak type $(1,1)$ fails. Our lower bounds follow from a deterministic projection construction with nonuniform parameters, and our upper bounds combine a common geometric stopping rule with annular convolution estimates. We also establish the $H^1$ to weak $L^1$ estimate on the imaginary axis of the associated analytic family and characterize weak type $(1,1)$ for general smooth homogeneous amplitudes with angular cancellation. As applications, these results resolve two endpoint questions posed by Grafakos  \cite{G91} in 1991.

\bigskip
\noindent\textbf{MSC2020.} Primary 42B20, 43A80; Secondary 42B25, 42B30, 22E25

\smallskip
\noindent\textbf{Keywords.} Heisenberg group; Singular Radon transform; Maximal truncation; Hardy space; Endpoint estimate

\section{Introduction}\label{intro}
Singular Radon transforms combine the cancellation of singular integral kernels with integration over lower-dimensional sets. On the Heisenberg group, the noncommutative group law changes the orientation of left translates of the horizontal plane. Consequently, classical Euclidean endpoint estimates for homogeneous singular integrals do not directly apply to convolution with measures supported on that plane. The purpose of this paper is to determine the optimal endpoint estimate for such operators and to study the corresponding Hardy space estimates for their analytic families.

\subsection{Main results}\label{main}
Geller and Stein \cite{GS82,GS84} established $L^p$ boundedness for $1<p<\infty$; the complete proof, including a correction to the announcement, is given in their subsequent paper \cite{GS84}. Subsequently, Grafakos \cite[Sections~1 and~5]{G91} proved boundedness from the group Hardy space $H^1$ to $\wt$ and asked whether the same operator is of weak type $(1,1)$. He also asked whether the Hardy space estimate extends to the entire imaginary axis of the analytic family used by Geller and Stein. For the analogous family associated with the parabola, Grafakos had obtained the Hardy space estimate on its critical line (see \cite[Theorem~2]{G91d}). Neither the strong $L^p$ estimates nor the Hardy space estimate at a single parameter determines the two Heisenberg endpoint assertions. We show that the first has a negative answer, determine the optimal modular estimate in its place, and answer the second affirmatively.

Throughout, $n\ge1$, $d:=2n$, and we identify $\C^n$ with $\R^d$. On $\HH:=\C^n\times\R$ we use Lebesgue measure (the Haar measure) and the product
\begin{equation}\label{law}
 (z,t)(w,v):=(z+w,t+v+B(z,w)),\qquad B(z,w):=2\operatorname{Im}(z\cdot\overline w).
\end{equation}
Let $\Om\in C^\infty(\ang)$ be complex valued with $\int_{\ang}\Om\dd\omega=0$. Put
$L(w):=|w|^{-d}\Om(w/|w|)$ for $w\ne0$. For $f\in C_c^\infty(\HH)$ and $x=(z,t)$ set
\begin{equation}\label{op}
 Af(x):=\pv\int_{\R^d} f(x(w,0)^{-1})L(w)\dd w
 =\pv\int_{\R^d} f(u,t+B(z,u))L(z-u)\dd u.
\end{equation}
The principal value omits $|w|\le\eps$ and lets $\eps$ decrease to zero. No parity condition is imposed on $\Om$. 

The class of distributions considered by Geller and Stein \cite[Theorem~1.1]{GS84} also permits a scalar multiple of the identity operator. Indeed, the pairing of a homogeneous distribution of degree $-d$ with $\xi(|w|)-\xi(2|w|)$ vanishes for any smooth compactly supported $\xi$ equal to one near zero. Polar integration identifies this pairing with $(\log 2)\int_{\ang}\Om\dd\omega$. The difference from the principal value is supported at zero and has degree $-d$, hence is a multiple of $\delta_0$ by the structure theorem for distributions supported at a point (H\"ormander \cite[Theorem~2.3.4]{Hor03}).

In addition to the principal value, we study the maximal operator over both truncation radii and the maximal operator associated with horizontal disks. With $\omega_d$ denoting the volume of the Euclidean unit ball in $\R^d$, we define
\begin{align}
 A_*f(x)&:=\sup_{0<\eps<N<\infty}
 \left|\int_{\eps<|w|<N} f(x(w,0)^{-1})L(w)\dd w\right|,\label{star}\\
 \A f(x)&:=\sup_{r>0}\frac1{\omega_d r^d}
 \int_{|w|<r}|f(x(w,0)^{-1})|\dd w. \label{disk}
\end{align}
We denote by $\A_{\mathrm{dyad}}$ the operator obtained by restricting the supremum in \eqref{disk} to $r\in2^\Z$. The disks in \eqref{disk} have dimension $d$ and Haar measure zero in $\HH$. Integrating over the full plane with constant weight instead gives the Heisenberg Radon transform studied by Strichartz \cite{Str91}. Strichartz's $L^{(d+2)/(d+1)}$ to $L^{d+2}$ estimate concerns the integral over the full plane through each point. In contrast, the operators in \eqref{star} and \eqref{disk} require estimates uniform in the truncation radii. The optimal modular growth is expressed in terms of the Young function
\begin{equation}\label{phi}
 \Phi_0(u):=u\log\log(\e^\e+u),\qquad u\ge0.
\end{equation}
We use $L\log\log L_{\mathrm{loc}}$ to denote the local Orlicz class associated with $\Phi_0$ in \eqref{phi}.

\begin{theorem}\label{upper}
Let $n\ge1$ and let $\Om\in C^\infty(\ang)$ have mean zero. For every measurable $f$ and $\lambda>0$ with $\int_{\HH}\Phi_0(|f|/\lambda)\dd x<\infty$,
\begin{equation}\label{mod}
 \big|\{x\in\HH:A_*f(x)+\A f(x)>\lambda\}\big|
 \le C_{n,\Om}\int_{\HH}\Phi_0(|f(x)|/\lambda)\dd x .
\end{equation}
Under this integrability hypothesis the principal value in \eqref{op} exists almost everywhere, with $|Af|\le A_*f$. For every $f\in L\log\log L_{\mathrm{loc}}(\HH)$, we have, almost everywhere,
\begin{equation}\label{diff}
 \lim_{r\downarrow0}\frac1{\omega_d r^d}
 \int_{|w|<r}|f(x(w,0)^{-1})-f(x)|\dd w=0 .
\end{equation}
\end{theorem}

To quantify the sharpness of the modular bound \eqref{mod}, for an operator $S$ and $B_0>0$ we consider the weak-type constant at level one among functions of essential supremum at most $B_0$:
\begin{equation}\label{cst}
 \mathfrak C_S(B_0):=\sup_{\substack{0<\|f\|_1<\infty\\ \|f\|_\infty\le B_0}}
 \frac{|\{x:|Sf(x)|>1\}|}{\|f\|_1}.
\end{equation}

\begin{theorem}\label{lower}
Let $S$ be $A$, $A_*$, $\A$, or $\A_{\mathrm{dyad}}$. Assume $\Om\not\equiv0$ in the first two cases. Then the quantity in \eqref{cst} satisfies
\begin{equation}\label{best}
 \mathfrak C_S(B_0)\sim\log\log B_0\qquad(B_0\ \text{large}).
\end{equation}
The lower bound holds even if the supremum is taken over nonnegative smooth functions of compact support, or over positive multiples of indicators of bounded measurable sets. In particular, $S$ fails to be of restricted weak type $(1,1)$. If a Young function $\Phi$ satisfies
$|\{|Sf|>\lambda\}|\le C\int_{\HH}\Phi(|f|/\lambda)$ for all bounded compactly supported $f$ and all $\lambda>0$, then $\Phi(u)\gtrsim u\log\log u$ for every sufficiently large $u$.
\end{theorem}

We next introduce the analytic family relevant to the second question. Let $\chi\in C_c^\infty(\R)$ equal one near zero, and write $g_\gamma$ for the entire continuation of $|t|^{\gamma-1}/\Gamma(\gamma/2)$ from $\operatorname{Re}\gamma>0$. With the principal value specified in Section~\ref{fam}, set
\begin{equation}\label{ag}
 K^\gamma:=\pv\left[g_\gamma(t)\chi(t/|z|^2)
       \frac{\Om(z/|z|)}{|z|^{d+2\gamma}}\right],\qquad A^\gamma f:=f*K^\gamma .
\end{equation}
In particular, $g_0=\delta_0$ and $A^0=A$. This agrees with the family of Geller and Stein \cite[Section~2]{GS84} when $\chi$ is their cutoff in the variable $t/|z|^2$.

\begin{theorem}\label{axis}
Let $n\ge1$, let $\Om\in C^\infty(\ang)$ have mean zero, and let $\chi$ be as in \eqref{ag}. For every $\tau\in\R$,
\begin{equation}\label{weakh}
 \|A^{i\tau}f\|_{\wt(\HH)}\le C\e^{c|\tau|}\|f\|_{H^1(\HH)},
\end{equation}
where $C,c$ depend only on $n,\Om,\chi$ and the choice of equivalent Hardy space norm. If $\Om\not\equiv0$, no $A^{i\tau}$ is of restricted weak type $(1,1)$.
\end{theorem}

For $\tau=0$, the Hardy space estimate \eqref{weakh} is due to Grafakos \cite{G91}. At zero, the negative assertion follows from Theorem~\ref{lower}; elsewhere on the axis it follows from the distribution of the kernel off its singular set. In Corollary~\ref{amp} we extend the Hardy space bound to arbitrary smooth homogeneous amplitudes with angular cancellation and characterize precisely when the weak $(1,1)$ estimate holds. This includes the even amplitudes in Geller and Stein \cite[Theorem~2.5]{GS84}.

For example, both the odd kernel $\Om(\omega)=\omega_1$ and the even kernel $\Om(\omega)=\omega_1^2-1/d$ satisfy Theorems~\ref{upper}--\ref{axis}. The sharpness of the modular estimate and the negative endpoint assertion at zero are unchanged by adding $c\id$ to $A$: the lower-bound tests in Section~\ref{cone} are separated from the support of the test functions, while the identity is of weak type $(1,1)$.

\subsection{Method and comparison}\label{meth}
The geometric properties underlying strong $L^p$ estimates differ from those required at the endpoint. Geller and Stein \cite{GS84} used analytic interpolation and the oscillation arising from the group law, while Ricci and Stein \cite{RS88} investigated singular kernels supported on homogeneous submanifolds of nilpotent groups. More recently, Jeon, Kim, and Oh \cite[Theorems~A and~B]{JKO26} characterized the $L^p$ boundedness, $1<p<\infty$, of global double Hilbert transforms along polynomial surfaces in $\mathbb H^1$ and obtained coefficient-uniform estimates for the associated rectangular maximal operators. Their maximal theorem for the zero polynomial implies $L^p$ boundedness of the horizontal disk maximal operator in \eqref{disk} on $\mathbb H^1$ for $1<p\le\infty$, since a disk is contained in a square of comparable area. Li, Song, Wang, and Wang \cite[Theorem~1.1]{LSWW26} determined the sharp range $2<p\le\infty$ for the circular maximal operator on $\mathbb H^1$. Polar integration also yields the disk bound in that range. Neither result determines the endpoint in \eqref{mod}: the first concerns product kernels and rectangular averages, whereas the second concerns averages over curves rather than disks.

A complementary connection is with the analysis of Lipschitz hyperplane fields. The horizontal directions at $(z,t)$ form the graph $W_z:=\{(w,B(z,w)):w\in\R^d\}$. The map $z\mapsto W_z$ is Lipschitz in the Grassmannian, since its unit normal is obtained by normalizing a vector with linear horizontal component and last coordinate one. For $|z|\le1$, the Euclidean averages on $W_z$ dominate the horizontal disk averages in \eqref{disk} up to fixed factors and a fixed enlargement of the radius. Long's local maximal estimate \cite[Theorem~1.7]{Long26}, applied on translates of a fixed ball with the input restricted to a fixed enlargement, yields the short-radius disk bound by a bounded-overlap covering. Homogeneous dilation then gives the global $L^p$ disk estimate for $2\le p\le\infty$. However, his bounds for odd kernels in \cite[Corollary~1.8]{Long26} are uniform over individual truncations and do not estimate their pointwise supremum. The differentiation statement \eqref{diff} reaches the larger class $L\log\log L_{\mathrm{loc}}$, containing locally square-integrable functions.

For lacunary maximal operators, Govindan Sheri, Hickman, and Wright \cite{GHW24} obtained $L^p$ estimates through regularity of iterated convolutions of dilated measures on homogeneous groups. This motivates the use of horizontal annuli and their reflections; the endpoint argument below needs, in addition, the precise support and singularity of the resulting convolution density.

In Euclidean space, Christ \cite{C88} introduced a geometric stopping argument for rough operators. Grafakos \cite{G91} adapted this approach to horizontal convolution by assigning scales to Hardy space atoms. Seeger, Tao, and Wright \cite[Theorems~1.1 and~1.2]{STW04} established weak $L\log\log L$ estimates for a class of singular maximal functions and singular Radon transforms, including the Hilbert transform along the parabola. Their method distinguishes length from thickness; see also their correction \cite{STW05} concerning the exceptional set. To obtain the Heisenberg estimate \eqref{mod}, we assign scales by controlling concentration in thin boxes adapted to the group law. A common selection based on all values of $|f|$ above the output level controls both the exceptional set and the $L^2$ norm of the sum of local averages. The convolution density of two annuli then yields a bound for the energy of the corresponding differences, with only logarithmic dependence on the height of $|f|$. The admissible height can therefore grow doubly exponentially in the separation of scales. The number of excluded scales produces the double logarithm in \eqref{mod}. A maximal inequality for annular sums with varying functions allows both truncation radii to vary.

The lower bounds require a different geometric construction. Grafakos \cite[Section~5]{G91} related the first endpoint question to the Hilbert transform along the parabola. Hu, Shi, and Zhou \cite{HSZ26} proved failure of weak type $(1,1)$ for the latter operator by combining a deterministic pair count with a support estimate in expectation for a finite recursive permutation model, related to random Cantor constructions of Chang, Shmerkin, and Suomala \cite{CSS26}. A related use of projections appears in Lai and Liu \cite[Theorem~1.1 and Section~3]{LL26}, who disproved weak type $(1,1)$ for the Euclidean lacunary spherical maximal operator by controlling the support and second moments of projections of random densities at several scales.

For the operators on $\HH$, the lower-bound construction must account for a kernel of size $R^{-d}$ on regions with horizontal volume comparable to $R^d$. We adapt the projection formulation in \cite{HSZ26} by using nonuniform coefficients in a finite digit expansion. The grouping by initial digits is related to the planar Kakeya constructions of Schoenberg \cite{Sch62} and Keich \cite[Section~2]{K99}, where the intersection parameters are chosen to minimize the union of thin triangles. The choice of coefficients in the present construction controls both the measure of the projection and the integral of the square of its multiplicity, with complementary powers of $R$. These estimates hold simultaneously for one deterministic configuration and yield the lower bound in \eqref{best}. In Section~\ref{comp} we distinguish the quantitative consequence of \cite{HSZ26} for the parabola from the weighted projection problem on the Heisenberg group, and explain why a direct change of weight in their estimates does not yield the required lower bound.

Finally, to establish \eqref{weakh}, we separate convolution in the central variable from the horizontal annular measures and estimate the latter by pairing atoms of comparable or separated scales. Removing the central cutoff produces a tail which is not necessarily integrable. By summing the central masses of the atoms first, we reduce its nonintegrable part to one application of a one-dimensional weak $(1,1)$ estimate. The resulting argument requires no parity in the homogeneous amplitude.

\subsection{Notation and outline}\label{not}
We collect the conventions used in the proofs. We write $o:=(0,0)$, $\dil_r(z,t):=(rz,r^2t)$, $D:=d+2$ for the homogeneous dimension, and $\D:=2^\Z$. The boxes
$\B_r:=\{(z,t):|z|\le r,\ |t|\le r^2\}$ and their left translates will serve as balls. We write $CQ:=x\B_{Cr}$ if $Q=x\B_r$. The corresponding centered maximal operator is denoted by $\M$. We invoke the maximal and differentiation theorems on homogeneous groups and the atomic description of $H^1$ as in Folland and Stein \cite{FS82}. An atom is supported in a ball $Q$, has integral zero and has absolute value at most $|Q|^{-1}$. For $\|f\|_{H^1}$ we take the infimum of $\sum_Q|\lambda_Q|$ over representations $f=\sum_Q\lambda_Q a_Q$ converging in $L^1$. These balls and the boxes used by Grafakos \cite{G91} contain one another up to fixed dilations. We write $\|h\|_{\wt}:=\sup_{\lambda>0}\lambda|\{|h|>\lambda\}|$.

All complex powers of positive numbers use the real logarithm. Distributional pairings are linear in the test function, and $L^2$ inner products are linear in the first entry. We use right convolution $f*\mu(x):=\int f(xy^{-1})\dd\mu(y)$. The measure $\widetilde\mu$ is the image of $\overline\mu$ under inversion. Thus $T_\mu f:=f*\mu$ satisfies $T_\mu^*=T_{\widetilde\mu}$ and $T_\mu T_\nu=T_{\nu*\mu}$. Unless specified otherwise, all radii in sums belong to $\D$. The notation $X\lesssim Y$ means $X\le CY$, with constants allowed to depend on the dimension and the fixed smooth functions. We use $X\sim Y$ when both inequalities hold.

The article is organized as follows. In Section~\ref{low} we prove the lower bounds, quantify the finite disk maximum, and compare the projection construction with the parabolic problem. In Section~\ref{ann} we establish the estimates for horizontal annuli. In Section~\ref{upp} we prove Theorem~\ref{upper} and complete the sharpness assertion. In Section~\ref{fam} we identify the analytic family and its truncations. In Section~\ref{atom} we prove Theorem~\ref{axis} and characterize weak type $(1,1)$ for general smooth homogeneous amplitudes. 

\section{A projection construction and the lower bounds}\label{low}
To prove the lower bounds, we construct a probability density whose integral over the plane through $(z,t)$ is at least $cR^d$ on a set of measure bounded below, with $|z|\sim R$. This compensates for the factor $R^{-d}$ in the kernel. The construction must be valid simultaneously at many scales, which leads to the following projection problem. We allow a real exponent $\beta\ge1$ to make the comparison with the parabola precise.

\subsection{Nonuniform spacing and overlap}\label{proj}
We begin with an elementary projection construction that yields a small support and a controlled second moment of the multiplicity, uniformly over a range of slopes. Let $m\ge1$ be an integer, $b:=16$, $N:=b^m$, and $\delta:=N^{-1}$. Using the $m$ digits $\xi_k(i)$ of $i$ in base $b$, indexed from the most significant digit, we define
\begin{equation}\label{dig}
 v_i:=i\delta=\sum_{k=1}^m\xi_k(i)b^{-k},\qquad
 u_i:=\sum_{k=1}^m a_k\xi_k(i)b^{-k},\qquad
 a_k:=(m-k+1)^{-1/\beta},\quad 0\le i<N .
\end{equation}
Both coordinates belong to $[0,1)$. For $s>0$, let
\begin{equation}\label{projf}
 p_i(s):=v_i-su_i,\qquad I_i(s):=[p_i(s)-\delta,p_i(s)+\delta],\qquad \mathcal H_s:=\sum_i\ind_{I_i(s)} .
\end{equation}
The projection satisfies
$s^{-1}p_i(s)=\sum_k(s^{-1}-a_k)\xi_k(i)b^{-k}$. Thus when $s^{-1}$ is near $a_k$, changing digit $k$ has little effect on the projection. When $m-k+1\sim R^\beta$ and $k<m$, adjacent parameters are spaced by $a_{k+1}-a_k\sim_\beta R^{-\beta-1}$. For $s\sim R$ this corresponds to the desired scale $R^{-\beta}$ in the coefficients of $p_i(s)$. The estimates below also account for the contributions of the subsequent digits.

\begin{lemma}\label{pair}
For $\beta\ge1$, let the points and multiplicity be as in \eqref{dig} and \eqref{projf}. Whenever $R\ge1$ and $(2R)^\beta\le m$,
\begin{equation}\label{pairb}
 \sup_{R\le s\le2R}|\supp \mathcal H_s|\lesssim_\beta R^{-\beta},
 \qquad \int_R^{2R}\int_\R \mathcal H_s(t)^2\dd t\,\frac{\dd s}{s}\lesssim_\beta R^\beta .
\end{equation}
\end{lemma}

\begin{proof}
For a given $s\in[R,2R]$, let $q:=\lfloor s^\beta\rfloor$ and $k:=m-q+1$. We partition the indices according to their first $k-1$ digits. For $0\le l<q$,
\begin{equation*}
 0\le sa_{k+l}-1\le\frac{q+1}{q-l}-1=\frac{l+1}{q-l}\le\frac{(l+1)^2}{q}.
\end{equation*}
The last inequality follows from $(l+1)(q-l)\ge q$. Within a group the centers have diameter at most
$(b-1)\sum_{l=0}^{q-1}b^{-k-l}(l+1)^2/q\lesssim b^{1-k}/q$.
After adding $2\delta$ for each of the $b^{k-1}$ groups, we obtain the bound $C/q+2b^{-q}\lesssim s^{-\beta}$.

We next estimate the contribution of intersecting intervals to the second moment. For $0\le i<j<N$ let $k$ denote the first digit at which $i$ and $j$ differ, and write $\Delta v:=v_j-v_i$ and $\Delta u:=u_j-u_i$. The estimate we need is
\begin{equation}\label{carry}
 \Delta u\le a_{k+1}\Delta v\qquad(k<m).
\end{equation}
Notice that \eqref{carry} is a one-sided estimate: a carry may reverse the order of the $u_i$.

To verify \eqref{carry}, let $g_h:=a_{h+1}-a_h$ and $r_h(i):=\sum_{\ell>h}\xi_\ell(i)b^{-\ell}$. Summing increments of $a_\ell$ yields
\begin{equation*}
 \Delta u=a_k\Delta v+\sum_{h=k}^{m-1}g_h(r_h(j)-r_h(i)).
\end{equation*}
The difference at $h=k$ is at most $\Delta v-b^{-k}$, since the $k$th digit increases by at least one. At $h>k$ it is bounded above by $b^{-h}$. Integrating $\beta^{-1}x^{-1-1/\beta}$ on $[m-h,m-h+1]$ gives $g_h$. Shifting this interval one unit to the left increases the integrand by a factor of at most $2^{1+1/\beta}\le4$ for $h\le m-2$. Consequently
\begin{equation*}
 \Delta u\le a_{k+1}\Delta v-g_k b^{-k}
 \left(1-\sum_{l=1}^\infty(4/b)^l\right)\le a_{k+1}\Delta v .
\end{equation*}

If $I_i(s)$ and $I_j(s)$ meet, then $|\Delta v-s\Delta u|\le2\delta$. For $h:=j-i\ge5$ this implies $\Delta u>\Delta v/(4R)$. By \eqref{carry} and $a_{k+1}=(m-k)^{-1/\beta}$ when $k<m$, we have $m-k<(4R)^\beta$; this is automatic if $k=m$. Since the first $k-1$ digits agree,
\begin{equation}\label{range}
 h<b^{m-k+1}\le b^{1+(4R)^\beta}.
\end{equation}
For this pair the set of possible $s$ has length at most $4\delta/\Delta u$. Hence
\begin{equation*}
 \int_R^{2R}|I_i(s)\cap I_j(s)|\,\frac{\dd s}{s}
 \le\frac{8\delta^2}{R\Delta u}\le\frac{32\delta}{h}
\end{equation*}
whenever the pair meets somewhere on the interval. Pairs with $|j-i|\le4$ contribute at most $2\delta\log2$ each. For each difference $h$ there are at most $N$ pairs. Expansion of the square and \eqref{range} therefore bound the integral by
$CN\delta(1+\sum_{5\le h\le b^{1+(4R)^\beta}}h^{-1})\lesssim_\beta R^\beta$, which proves the second inequality in \eqref{pairb}.
\end{proof}

Since $\int \mathcal H_s=2$, the support estimate alone forces $\int \mathcal H_s^2\gtrsim R^\beta$. The second estimate in \eqref{pairb} shows that on average the intersections cost no more than this. The two bounds in \eqref{pairb} thus permit a common output level for different values of $R$.

\subsection{Lower bounds on disjoint regions}\label{cone}
We apply the preceding projection estimates at multiple scales to construct a single function for which each of a family of disjoint output regions contributes a fixed positive measure. We now take $\beta=d$. When $\Om\ne0$, multiplication by a constant of modulus one ensures that $\operatorname{Re}\Om$ is bounded below by a positive constant in a neighborhood of some $\theta\in\ang$. For the disk maximal operators alone, $\theta$ may be arbitrary. With $e:=-i\theta$ we have $B(z,e)=2\scal{z}{\theta}_{\R}$. For a small constant $\kappa>0$, we set
\begin{equation*}
 W_R:=\{z=(s/2)\theta+y:R\le s<2R,\ y\perp\theta,\ |y|\le\kappa R\}.
\end{equation*}
Here orthogonality is real and $\dd z=\frac12\dd s\dd y$. Thus $|W_R|\sim R^d$. For sufficiently small $\kappa$ and sufficiently large $R_0$, we have, for $R\ge R_0$, $z\in W_R$ and $|u|\le2$,
\begin{equation}\label{pos}
 |z-u|\sim R,\qquad \operatorname{Re}L(z-u)\ge cR^{-d}
\end{equation}
in the singular integral case.

For an integer $J\ge1$, let $T:=2^JR_0$ and $m:=\lceil T^d\rceil$. The same set of points \eqref{dig} is used for all $R=2^jR_0$, $0\le j<J$. Let $\phi,\psi$ be nonnegative smooth functions of integral one supported in the unit ball of $\R^d$ and in $(-1,1)$, respectively. Their subscripts indicate Euclidean dilations preserving the integral. We define
\begin{equation}\label{test}
 \eps:=\frac{\delta}{100T},\qquad f_J(u,v):=\frac1N\sum_{i=0}^{N-1}
       \phi_\eps(u-u_i e)\psi_{\delta/4}(v-v_i).
\end{equation}
The support lies in a fixed compact set and $\|f_J\|_1=1$. The unweighted plane integral of $f_J$ for $z\in W_R$ is
\begin{equation}\label{gz}
 G_z(t):=\int_{\R^d} f_J(u,t+B(z,u))\dd u .
\end{equation}
By \eqref{gz}, $\int_\R G_z(t)\dd t=1$, and
\begin{equation*}
 0\le G_z(t)\le C \mathcal H_s(t).
\end{equation*}
Indeed, $B(z,u_i e)=su_i$ and $|B(z,u-u_i e)|\le2|z|\eps<\delta/4$ on the $i$th summand. Its contribution is bounded by $C/(N\delta)=C$. By \eqref{pairb},
\begin{equation}\label{fiber}
 |\supp G_z|\lesssim R^{-d},\qquad
 \int_{W_R}\int_\R G_z^2\dd t\dd z
 \lesssim R^{d-1}\int_R^{2R}\int_\R \mathcal H_s^2\dd t\dd s\lesssim R^{2d}.
\end{equation}
For sufficiently small $c_1>0$ we have $\int_{\{G_z\le c_1R^d\}}G_z\le c_1R^d|\supp G_z|\le1/2$, uniformly for $z\in W_R$. For $E_R:=\{(z,t):z\in W_R,\ G_z(t)>c_1R^d\}$, Cauchy--Schwarz gives
\begin{equation*}
 cR^d\le\tfrac12|W_R|\le\int_{E_R}G_z(t)\dd z\dd t\lesssim R^d|E_R|^{1/2}.
\end{equation*}
Thus $|E_R|\gtrsim1$. By \eqref{pos} and \eqref{op}, $\operatorname{Re}Af_J\ge cR^{-d}G_z$ there. A single annulus can include all the contributing points, and a disk with dyadic radius in $[CR,2CR]$ includes them as well. Hence for each $S$ in Theorem~\ref{lower} there exists $\lambda_0>0$ independent of $J$ such that
\begin{equation}\label{many}
 |\{|Sf_J|>\lambda_0\}|\gtrsim J .
\end{equation}
Here the intervals of $s$ are pairwise disjoint. All points contributing to \eqref{many} are horizontally separated from the support of $f_J$ in \eqref{test}. The argument therefore also applies to $A+c\id$ and, by increasing $R_0$, to any fixed inner truncation of $A$.

The same construction quantifies the weak-type constant of the disk maximum over a finite block of radii. For $r_0>0$ and $J\ge1$, it yields
\begin{equation}\label{fmax}
 \left\|\max_{0\le j<J}\frac1{\omega_d(2^jr_0)^d}
   \int_{|w|<2^jr_0}|f(\,\cdot\,(w,0)^{-1})|\dd w
   \right\|_{\wt}
 \lesssim J\|f\|_1,
\end{equation}
with the factor $J$ optimal up to a dimensional constant. Indeed, each normalized disk average is an $L^1$ contraction, so summing the $J$ distribution bounds proves \eqref{fmax}. For the lower bound, take $r_0$ to be a sufficiently large fixed multiple of $R_0$ so that the disk of radius $2^jr_0$ contains all the contributing horizontal displacements on $E_{2^jR_0}$. The disjointness of these sets and \eqref{many} prove sharpness of \eqref{fmax}; dilation then permits arbitrary $r_0$. The linear growth here concerns disk averages on $\HH$, unlike the logarithmic lower bound of Lai and Liu \cite[Theorem~1.1]{LL26} for Euclidean lacunary spherical averages.

The same argument through \eqref{many} applies when $\phi,\psi$ are the normalized indicators of the unit ball and of $(-1,1)$, respectively. Since the central intervals in \eqref{test} are disjoint, the resulting function is a constant multiple of an indicator. In particular the assertion about restricted weak type uses only integrals separated from their singularity.

In either construction the central supports have pairwise disjoint interiors, so $\|f_J\|_\infty\le C\eps^{-d}/(N\delta)\le\exp(C'm)$. We choose $C_0$ sufficiently large that $M_J:=\exp(C_0 2^{Jd})\ge\|f_J\|_\infty/\lambda_0$. For $M_J\le B_0<M_{J+1}$, testing \eqref{cst} with $f_J/\lambda_0$ yields $\mathfrak C_S(B_0)\gtrsim J\gtrsim\log\log B_0$. Moreover, convexity and $\Phi(0)=0$ imply
\begin{equation*}
 J\lesssim\int_{\HH}\Phi(|f_J|/\lambda_0)\le\frac{\Phi(M_J)}{\lambda_0 M_J}.
\end{equation*}
Monotonicity of $\Phi(u)/u$ on $[M_J,M_{J+1})$ proves the asserted lower bound for every large $u$.

\subsection{Comparison with the parabola}\label{comp}
To compare the preceding construction with the parabolic case, we introduce the weighted projection operator and its associated measure:
\begin{equation}\label{wproj}
 \mathcal R_\beta F(s,t):=s^{-\beta}\int_\R F(u,t+su)\dd u,\qquad
 \dd\mu_\beta(s,t):=s^{\beta-1}\dd s\dd t,\qquad s>0 .
\end{equation}
We define $F$ by \eqref{test}, now with a one-dimensional $\phi$, $u_i$ in place of $u_i e$, and $m:=\lceil T^\beta\rceil$. For $\mathcal R_\beta$ in \eqref{wproj}, let $G_s(t):=s^\beta\mathcal R_\beta F(s,t)$. By \eqref{pairb}, $|\supp G_s|\lesssim R^{-\beta}$ and $\int_{[R,2R]\times\R}G_s^2\dd\mu_\beta\lesssim R^{2\beta}$. Since $\int G_s=1$, the argument following \eqref{fiber} gives a set of $\mu_\beta$ measure bounded below at each scale on which $\mathcal R_\beta F>c$. For $\beta=1$, let $g(u,v):=F(u,v+u^2)$. For $x$ sufficiently large,
\begin{equation*}
 \pv\int_\R g(x-h,y-h^2)\,\frac{\dd h}{h}
 =\int_\R\frac{F(u,y-x^2+2xu)}{x-u}\dd u
 \gtrsim \mathcal R_1F(2x,y-x^2).
\end{equation*}
The change of output variables has Jacobian $2$. For the parabola, this provides a deterministic alternative to the construction of Hu, Shi, and Zhou \cite[Theorem~1.1]{HSZ26}. The same calculation of the height gives necessity of the double logarithm in the estimate of Seeger, Tao, and Wright \cite[Section~1.3.6]{STW04}.

In fact, the sharpness for the parabola can also be deduced quantitatively from the construction in \cite[Sections~4.3--4.7]{HSZ26}. To see this, use their notation $J,m,N,T_{\mathrm{end}},L,A,\nu$, with $m\sim e^{2J}$, $N=4^m$, $T_{\mathrm{end}}\sim e^J$, $L\sim m$, and $L\nu(A)\gtrsim JN$ by their (4.51) and (4.62). The thin-source width in (4.63) may be chosen as $\epsilon=c/m$: outside the $t\epsilon/2$-neighborhoods in the $x$-variable of the strip boundaries, the expression in (4.66) equals $t^2n(t,x)$. The union of these neighborhoods has $\nu$-measure at most
\[
 C N\epsilon\int_{2000}^{T_{\mathrm{end}}}t^{-2}\dd t
 \lesssim N\epsilon.
\]
For small absolute $c$ this is less than $\nu(A)/4$. The smoothing in (4.68)--(4.70) preserves the mass, does not increase the height above one, and may be taken with smoothing radius less than one. In their affine embedding (4.74)--(4.78), one may choose $b\sim N^{-1}$ and $a\sim b/T_{\mathrm{end}}$ with sufficiently small absolute proportionality constants: the source has coordinate widths $O(N)$ and the transformed slope before this embedding is at least $T_{\mathrm{end}}^{-1}$. The resulting function and threshold satisfy
\[
 \frac{\|f_J\|_\infty}{\theta_J}
 \lesssim\frac{b}{a^2\epsilon L}
 \lesssim NT_{\mathrm{end}}^2\le\exp(Ce^{2J}),
 \qquad
 \frac{\theta_J|V_J|}{\|f_J\|_1}\gtrsim J,
\]
where the latter bound follows from (4.79) in \cite{HSZ26}. Convexity of a proposed Young function and monotonicity of its ratio to the argument, as in Section~\ref{cone}, now force the double logarithm. Thus the additional feature of our projection construction is its applicability for $\beta>1$, rather than the necessity of the double logarithm in the planar case alone.

The role of the nonuniform intersection parameters becomes apparent upon comparison with the estimates of Hu, Shi, and Zhou \cite[Theorem~3.1]{HSZ26}. In their notation, with $N=4^m$, $W_R=[R,\e R]\times\R$, $R\ge2000$ and $m\ge R^2$, the strip multiplicity $n_\omega$ satisfies
\[
 \int_{W_R}n_\omega^2\frac{\dd t\dd x}{t}\lesssim Nm/R^2,
 \qquad \EE\int_{W_R}\ind_{\{n_\omega>0\}}\frac{\dd t\dd x}{t}\lesssim NR^2/m .
\]
The change of variables $(s,z)=(1/t,-x/t)$ used by Hu, Shi, and Zhou \cite[Section~4.6]{HSZ26} sends $s^{\beta-1}\dd s\dd z$ to $\dd\nu=t^{-\beta-2}\dd t\dd x$; the corresponding weighted multiplicity is $Y=t^{\beta+1}n_\omega$, because the change of the line parameter has Jacobian $t$. Consequently the support and second-moment bounds imply
\[
 \frac{\lambda}{N}\EE\nu(W_R\cap\{Y>\lambda\})
 \lesssim_\beta\min\left\{\frac{\lambda}{mR^{\beta-1}},
                 \frac{mR^{\beta-1}}{\lambda}\right\}.
\]
For $\beta>1$ this upper bound is summable over a geometric progression of $R$, uniformly in the common level $\lambda$. Thus under the direct change of weight these two estimates bound the expected accumulation at any common level, rather than supplying the desired growing lower estimate. The nonuniform parameters in \eqref{dig} avoid this obstruction.

\section{Horizontal annuli and maximal partial sums}\label{ann}
We turn to the upper bound. The principal geometric fact is that the convolution of two horizontal annuli has a density. We determine the support of this density and estimate its singularity. Its translation estimates control sums in $L^2$, while its pointwise bounds will control the cost of removing local averages.

\subsection{The density of a convolution}\label{dens}
We first derive the density and translation estimates for the convolution of two horizontal annular measures. For $\psi\in C_c^\infty(\R^d)$ supported in $1/2\le|w|\le2$, let
\begin{equation}\label{annm}
 M_r(\dd w,\dd t):=r^{-d}\psi(w/r)\dd w\,\delta_0(\dd t),\qquad
 T_r f:=f*M_r,\qquad H_r:=M_r*\widetilde M_r .
\end{equation}
At this point the integral of $\psi$ need not vanish. At unit scale, \eqref{law} gives
\begin{equation}\label{cross}
 (M_h*\widetilde M_1)(z,t)=
 \int_{\R^d} h^{-d}\psi(w/h)\overline{\psi(w-z)}
              \delta_0(t-B(w,z))\dd w .
\end{equation}
Indeed, the product of $(w,0)$ and $(w-z,0)^{-1}$ is $(z,B(w,z))$. For $z\ne0$ the functional $w\mapsto B(w,z)$ has norm $2|z|$. Integrating in its normal direction yields
\begin{equation*}
 H_1(z,t)=|z|^{-1}F(z,z/|z|,t/|z|),
\end{equation*}
where $F$ is smooth and compactly supported in the first and last variables. For smoothness, on each of finitely many charts of the sphere one can choose a smooth orthonormal frame whose first vector is the normal. In these coordinates the density is obtained by integrating a smooth function of bounded support over the other $d-1$ variables. The projection of the total variation onto $\R^d$ is dominated by the convolution of two integrable densities, so there is no residual mass on $z=0$. Scaling gives
\begin{align}
 \supp H_r&\subset\{(z,t):|z|\le Cr,\ |t|\le Cr|z|\},\label{hs}\\
 |H_r(z,t)|&\lesssim r^{-d-1}|z|^{-1},\qquad
 |\nabla_z H_r(z,t)|+r|\partial_t H_r(z,t)|
 \lesssim r^{-d-1}|z|^{-2}.\label{hd}
\end{align}
The reverse product $\widetilde M_r*M_r$ satisfies the same bounds by replacing the amplitude by its reflected conjugate. We also require the density $H_{h,1}:=M_h*\widetilde M_1$ in \eqref{cross} for $h\le1/8$. Substituting $w=hv$ makes the normal factor $(2h|z|)^{-1}$. Since $|z|\ge1/2-2h$, differentiation gives
\begin{equation}\label{sep}
 \supp H_{h,1}\subset\{1/4\le|z|\le3,\ |t|\le Ch\},
 \qquad \|\nabla^k H_{h,1}\|_\infty\lesssim h^{-1-k}\quad(0\le k\le2).
\end{equation}
Here $\nabla$ denotes the full Euclidean gradient.

Each vertical section of the support in \eqref{hs} has thickness $O(|z|)$ at unit scale. Thus the integral of the derivative bound near $z=0$ is controlled by $\int_0^1 a^{d-2}\dd a$, finite even when $d=2$. In integration by parts on $|z|>\epsilon$ the inner boundary term is $O(\epsilon^{d-1})$. Hence $H_1$ has integrable weak derivatives. For $y\in\B_h$, $h\le r$, we obtain
\begin{equation}\label{tran}
 \|H_r(y^{-1}\cdot)-H_r\|_1+\|H_r(\cdot\,y^{-1})-H_r\|_1\lesssim h/r .
\end{equation}
For $r=1$ we join $o$ to $y$ by the coordinate segment. Both translations along it preserve volume and have speed $O(h)$ on the enlarged support by \eqref{law}. Integration of the derivative along this segment, justified by smooth approximation in $W^{1,1}$, and dilation establish \eqref{tran}.

\subsection{Maximal partial sums with fixed or varying functions}\label{part}
The translation estimate \eqref{tran} yields almost orthogonality between annular operators. We use it to control maximal partial sums, including sums in which the function depends on the radius. Let a symmetric nonnegative $p\in C_c^\infty(\HH)$ supported in $\B_1$ with integral one. We write
\begin{equation}\label{avg}
 p_r:=r^{-D}p\circ\dil_{1/r},\qquad P_rf:=f*p_r .
\end{equation}
These smooth averages approximate the tails of annular sums. We need both a fixed-function estimate and a variable-function estimate.

\begin{lemma}\label{max}
Suppose $\int\psi=0$. For $g\in L^2(\HH)$,
\begin{equation}\label{fix}
 \left\|\sup_{a\le b}\left|\sum_{a\le r\le b}T_rg\right|\right\|_2
 +\left(\sum_r\|T_rg\|_2^2\right)^{1/2}\lesssim\|g\|_2 .
\end{equation}
For a finitely supported family $(u_r)_{r\in\D}$ in $L^2$ and any integer $L_0\ge1$, put
$X^2:=\sum_r\|T_ru_r\|_2^2$ and $Y^2:=\sum_r\|u_r\|_2^2$. Then
\begin{equation}\label{vary}
 \left\|\sup_{a\le b}\left|\sum_{a\le r\le b}T_ru_r\right|\right\|_2
 \lesssim \sqrt{1+L_0}\,X+2^{-L_0/4}Y .
\end{equation}
Both conclusions hold if a fixed smooth compactly supported density is added to $M_1$ before dilation, provided the resulting measure has total mass zero.
\end{lemma}

\begin{proof}
All terms in the reflected convolution involving an added smooth density are smooth of compact support, so \eqref{tran} still holds. For $h\le r$ it implies
\begin{align}
 \|T_h^*T_r\|_{2\to2}+\|T_hT_r^*\|_{2\to2}&\lesssim(h/r)^{1/2},\label{ort}\\
 \|(\id-P_h)T_r\|_{2\to2}&\lesssim(h/r)^{1/2},\qquad
 \|P_rT_h\|_{2\to2}\lesssim h/r .\label{cut}
\end{align}
For example, the kernel of $(T_h^*T_r)(T_h^*T_r)^*$ is $M_h*(\widetilde M_r*M_r)*\widetilde M_h$. The zero mass of the left factor and \eqref{tran} give an $L^1$ bound $Ch/r$. Taking the square root establishes the first bound in \eqref{ort}. Reflecting the measures gives the other product in \eqref{ort}. Replacing the outer measures by $\delta_o-p_h$ proves the first estimate of \eqref{cut}. The last estimate in \eqref{cut} follows from cancellation in $M_h*p_r$ and the smoothness of $p_r$. The same argument applies to $p_r*M_h$, using right translations.

We first consider a finite set of radii, with all missing terms set to zero. For a fixed function $g$, let $U:=\sum_rT_rg$. By \eqref{ort}, the square roots of the two bounds for the products are summable in the difference of the dyadic indices. The Cotlar--Stein lemma (see Stein \cite[Chapter~VII]{St93}) implies $\|U\|_2\lesssim\|g\|_2$. The map $g\mapsto(T_rg)_r$ composed with its adjoint has entries $T_rT_{r'}^*$ of norm at most $C2^{-|\log_2(r/r')|/2}$. Young's inequality on $\Z$ gives the square sum in \eqref{fix}.

To prove the maximal bound we compare each tail with its smooth average. For $b\in\D$,
\begin{equation}\label{tail}
 \sum_{r\ge b}T_rg=P_bU+\sum_{k\in\Z}D_{b,k}T_{2^kb}g,\qquad
 D_{b,k}:=\begin{cases}\id-P_b,&k\ge0,\\-P_b,&k<0.\end{cases}
\end{equation}
The first term is bounded by $C\M U$. For a given $k$, let $V_b:=D_{b,k}T_{2^kb}$. Using \eqref{cut} for each factor and \eqref{ort} for the product yields
\begin{equation*}
 \|V_b V_{b'}^*\|_{2\to2}
 \lesssim\min\{2^{-|k|},2^{-|\log_2(b/b')|/2}\}
 \le 2^{-|k|/2}2^{-|\log_2(b/b')|/4}.
\end{equation*}
The same matrix argument gives
$\|\sup_b|V_bg|\|_2\le(\sum_b\|V_bg\|_2^2)^{1/2}\lesssim2^{-|k|/4}\|g\|_2$.
Summing over $k$ and expressing interval sums as differences of two tails establish the uniform estimate. Increasing the finite range of radii proves \eqref{fix}.

For the variable-function estimate, let $U:=\sum_r T_ru_r$. In the expansion of $\|U\|_2^2$ the pairs at distance at most $L_0$ in the dyadic indices contribute at most $(2L_0+1)X^2$ by Cauchy--Schwarz. For each larger distance $k$, using \eqref{ort} followed by Cauchy--Schwarz yields
\begin{equation*}
 \|U\|_2^2\lesssim(1+L_0)X^2+\sum_{k>L_0}2^{-k/2}Y^2
 \lesssim (1+L_0)X^2+2^{-L_0/2}Y^2 .
\end{equation*}
The identity \eqref{tail} remains valid with $u_r$ in place of $g$ in the term indexed by $r$. For $W:=(\sum_r|T_ru_r|^2)^{1/2}$, positivity of the same average $P_b$ in every term gives
\begin{equation*}
 \left|\sum_{|k|\le L_0}D_{b,k}T_{2^kb}u_{2^kb}\right|
 \le\sqrt{2L_0+1}\,(W+P_bW).
\end{equation*}
In this estimate Cauchy--Schwarz is applied to the sum inside the positive operator $P_b$. After taking the supremum in $b$, the $L^2$ norm is at most $C\sqrt{1+L_0}\,X$. For $|k|>L_0$ the square sum over $b$ of the $L^2$ norms is at most $C2^{-|k|}Y^2$ by \eqref{cut}. Summing the square roots and using $\sup_b|P_bU|\lesssim\M U$ proves \eqref{vary}.
\end{proof}

\subsection{Reduction to dyadic radii}\label{red}
The full range of sharp truncations can be recovered from maximal partial sums and positive annular averages. Let $\varphi\in C_c^\infty(\R^d)$ be radial and nonincreasing, equal to one on the unit ball and zero for $|w|\ge2$, and let $\eta(w):=\varphi(w)-\varphi(2w)$, so that $\sum_{r\in\D}\eta(w/r)=1$ for $w\ne0$. In \eqref{annm} we now take $\psi:=\eta L$. Its integral vanishes. Let $N_r$ denote the same convolution with $\psi$ replaced by a smooth nonnegative function $\theta$ supported in $1/2\le|w|\le2$ and at least one on $3/4\le|w|\le3/2$. Write
\begin{equation}\label{dymax}
 \Tmax_*f:=\sup_{a\le b}\left|\sum_{a\le r\le b}T_rf\right|,
 \qquad \Nmax f:=\sup_{r\in\D} N_r|f| .
\end{equation}
The square sum in \eqref{fix} applied to $N_r-(\int\theta)P_r$, together with the pointwise bound by $\M$ for $P_r$, yields
\begin{equation}\label{red2}
 \|\Tmax_*f\|_2+\|\Nmax f\|_2\lesssim\|f\|_2,\qquad
 A_*f+\A f\lesssim\Tmax_*f+\Nmax f .
\end{equation}
Indeed, the disk of radius $s$ is covered up to its center by the annuli $3r/4\le|w|\le3r/2$ with $r\le2s$, and $\sum_{r\le2s}(r/s)^d\lesssim1$. Thus $\A f\lesssim\Nmax f$. On inserting the partition into a sharply truncated integral, the complete annuli form an interval of dyadic radii. Only a bounded number of annuli meet either endpoint, and each of their contributions is at most $C\A f$.

\section{The sharp modular estimate}\label{upp}
We first establish \eqref{mod} at level one for bounded functions of compact support and then pass to general functions. Let
$f_0:=f\ind_{\{|f|\le1\}}$, $F:=f-f_0$, $\mu:=|F|\dd x$ and $M:=\|F\|_1$. By \eqref{red2} and $\|f_0\|_2^2\le\|f_0\|_1$, the contribution of $f_0$ has squared $L^2$ norm at most $C\|f_0\|_1$. We may assume $M>0$. The selection of the pieces of $F$ depends on spatial concentration rather than separate bounds for their heights.

\subsection{A common stopping rule}\label{stop}
The stopping rule assigns a radius to each portion of $F$ according to its mass in a box. The geometry of horizontal translates dictates the shape of the resulting exceptional set. For $a,r>0$ define
\begin{equation}\label{box}
 P(x;a,r):=x\{(z,t):|z|\le a,\ |t|\le ar\},\qquad
 |P(x;a,r)|=c_d a^{d+1}r,\qquad c_d:=2\omega_d .
\end{equation}
In the selection procedure we require $a\le r$.
If $y=x(z,t)\in P(x;a,r)$ and $|w|\le2r$, then
$y(w,0)=x(z+w,t+B(z,w))$, with $|z+w|\le3r$ and $|t+B(z,w)|\le5ar$. Thus one box
\begin{equation}\label{cover}
 x\{(z,t): |z|\le 3r,\ |t|\le5ar\}
\end{equation}
covers all such translates. Its volume is comparable to $ar^{d+1}$. This volume determines the threshold in the selection procedure.

Beginning at a sufficiently large dyadic radius $r$, we halve it at each step. At a given radius, whenever some $x$ and dyadic $a\le r$ satisfy
\begin{equation}\label{sel}
 \mu_{\mathrm{rem}}(P(x;a,r))>c_d ar^{d+1},
\end{equation}
we remove all remaining mass in that box, assign it radius $R:=2r$, and include the box \eqref{cover} in an exceptional set $E$. Here $\mu_{\mathrm{rem}}$ denotes the restriction of $\mu$ to the portion still unassigned. If $B_1:=\|F\|_\infty$, \eqref{sel} forces $a>r B_1^{-1/d}$. Each selection therefore removes more than $c_d B_1^{-1/d}r^D$ in mass. This justifies the starting scale and the finiteness of each step.

The final residual measure is dominated by the residual at the end of every step. The stopping condition at $a=r$ bounds its average by one over every left translate of $\B_r$. Differentiation shows that this density is at most one almost everywhere. Since its nonzero values would be larger than one, it vanishes almost everywhere. Denote the pieces of assigned radius $R$ by $F_R$ and put $\mu_R:=|F_R|\dd x$. They form a measurable partition of the support of $F$, and $|E|\lesssim M$. The portions remaining at the end of step $r$ are precisely those subsequently assigned radii $R\le r$. This explains the factor two in the assignment and gives
\begin{equation}\label{cum}
 \sum_{R\le r}\mu_R(P(x;a,r))\le c_d ar^{d+1}
 \quad(a,r\in\D,\ a\le r).
\end{equation}
Boxes with constant multiples of these widths satisfy the same estimate up to a constant by increasing both parameters. For $s<R$ dyadic we have $s\le R/2$. Thus \eqref{cover} implies
\begin{equation}\label{van}
 T_su=N_su=0\quad\text{a.e. on }E^c
 \qquad (|u|\le |F_R|,\ s<R).
\end{equation}
This assertion holds for representatives supported on the selected sets and hence, by Fubini, for arbitrary representatives.

We next control the sum of all the smooth averages. Let $G_R:=\mu_R*p_R$ and $G:=\sum_R G_R$. By \eqref{cum} with $a=r=R$, $G_R\lesssim1$. More importantly,
\begin{equation}\label{good}
 \|G\|_2^2\lesssim M .
\end{equation}
Indeed, support of $p_S$ and the group law give
\begin{equation*}
 \int_{x\B_R}\sum_{S\le R}G_S(y)\dd y
 \le\sum_{S\le R}\mu_S(x\B_{CR})\lesssim R^D.
\end{equation*}
Inserting the formula for $G_R$ and interchanging integrations yields
\begin{equation*}
 \int G_R\sum_{S\le R}G_S
 \lesssim\int R^{-D}\left(\int_{x\B_R}\sum_{S\le R}G_S(y)\dd y\right)\dd\mu_R(x)
 \lesssim\|\mu_R\|.
\end{equation*}
Summing over $R$ accounts for at least half the terms in the square of $G$. This proves \eqref{good} without a separate summation over the heights of $F$.

\subsection{Energy on one annulus}\label{one}
Let $R,s\in\D$ with $s\ge R$. For a function $u$ dominated in modulus by $F_R$, we subtract its average $P_Ru$ defined in \eqref{avg}. At horizontal distances smaller than $R$ we will use both the height and the mass of $u$. At larger distances the subtraction allows us to differentiate the convolution density.

\begin{lemma}\label{diag}
If $|u|\le|F_R|$ and $\|u\|_\infty\le2^\ell$, $\ell\ge1$, then for $b:=u-P_Ru$,
\begin{equation}\label{eng}
 \|T_s b\|_2^2\lesssim
 \left[\frac Rs+(1+\ell)\left(\frac Rs\right)^d\right]\|u\|_1.
\end{equation}
The estimate holds for every smooth annular density of Section~\ref{dens}, including that of $N_s$.
\end{lemma}

\begin{proof}
Let $\sigma:=(|u|+P_R|u|)\dd x$. For every fixed $C$ and every $0<a\le Cs$ we have
\begin{equation}\label{mass}
 \sigma(P(x;a,s))\lesssim_C
 \begin{cases}
 as\min\{R^d,2^\ell a^d\},&0<a\le R,\\
 a^{d+1}s,&R\le a\le Cs.
 \end{cases}
\end{equation}
Recall that \eqref{box} defines $P(x;a,s)$ also for nondyadic widths and for $a>s$. If $a\le R$, we partition the central interval into $O(s/R)$ intervals of length at most $2aR$. Rounding $a$ up to a dyadic number at most $R$, we apply \eqref{cum} to each box. Its $|u|$ mass is $O(aR^{d+1})$. The average $P_R|u|$ is bounded by $G_R\lesssim1$, and both densities are at most $2^\ell$. The smaller of the two estimates proves the first line of \eqref{mass}. For $a\ge R$, one can use $O_C(s/a)$ balls of radius comparable to $a$ with centers differing only in the central coordinate. Each has $\sigma$ mass $O(a^D)$ by \eqref{cum} and the bound on $G_R$. These arguments also allow fixed enlargements in both coordinates.

Since $T_s^*T_s=T_{H_s}$ by \eqref{annm} and the convolution convention, and $\|b\|_1\le2\|u\|_1$, it suffices to bound $b*H_s$ pointwise. Let $\zeta$ be a smooth cutoff equal to one for $|z|\le8$ and zero for $|z|\ge16$, and write
$H_s^0:=\zeta(z/R)H_s$ and $H_s^1:=H_s-H_s^0$.
On $|z|\sim a$ the kernel is supported in $|t|\lesssim sa$. If $y^{-1}x=(z,t)$ is in this region, then $y\in P(x;Ca,s)$, since inversion is negation. By \eqref{hd}, \eqref{mass}, and $|b|\dd x\le\sigma$,
\begin{align*}
 |b*H_s^0(x)|
 &\lesssim \sum_{a\lesssim R}\frac{\sigma(P(x;Ca,s))}{s^{d+1}a}\\
 &\lesssim (R/s)^d\left(1+\sum_{k\ge0}\min\{1,2^{\ell-kd}\}\right)
 \lesssim (1+\ell)(R/s)^d .
\end{align*}
The first term in parentheses accounts for the bounded number of widths comparable to $R$. The logarithmic factor comes from $R2^{-\ell/d}\lesssim a\lesssim R$.

For the other term, associativity gives $b*H_s^1=u*J$ with
$J:=(\delta_o-p_R)*H_s^1$. The order of the factors in $J$ is important because convolution is noncommutative. If $v=(w,\tau)\in\B_R$, then
\begin{equation*}
 v^{-1}(z,t)=(z-w,t-\tau-B(w,z)),\qquad
 |\tau+B(w,z)|\le R^2+2R|z|.
\end{equation*}
Consequently $J$ vanishes unless $7R\le|z|\le Cs$ and $|t|\le Cs|z|$. For $|z|\sim a$ in that range, \eqref{hd} along the translation segment gives
\begin{equation*}
 |J(z,t)|\lesssim \frac{1}{s^{d+1}a^2}
 \left(R+\frac{R^2+Ra}{s}\right)\lesssim\frac{R}{s^{d+1}a^2}.
\end{equation*}
Differentiation of the cutoff introduces a factor $O(R^{-1})$ only where $a\sim R$, which obeys the same bound. The second line of \eqref{mass} now gives
\begin{equation*}
 |u*J(x)|\lesssim\sum_{R\lesssim a\lesssim s}
 \frac{R\,a^{d+1}s}{s^{d+1}a^2}
 =\frac Rs\sum_{R\lesssim a\lesssim s}(a/s)^{d-1}\lesssim R/s ,
\end{equation*}
since $d\ge2$. Combining the two estimates proves \eqref{eng}.
\end{proof}

In the estimate \eqref{eng}, the contribution from $H_s^1$ requires only the cancellation of $\delta_o-p_R$; no higher-order vanishing moments are needed.

\subsection{Counting the scales and passing to the limit}\label{sum}
We now specify the height threshold. For a scale ratio $s/R=2^j$ the logarithm of the admissible height may grow exponentially in $j$ by \eqref{eng}. We choose the exponent small enough to absorb the factor arising from the supremum in \eqref{vary}.

\begin{proof}[Proof of Theorem~\ref{upper}]
We initially restrict attention to finitely many assigned radii and a finite interval of output radii. In this proof $F$ temporarily denotes the sum of the selected $F_R$, with missing terms set to zero; the exceptional set and $M$ still refer to the original function. For the positive averages we use $|F_R|$ in place of $F_R$. With the averages $P_R$ in \eqref{avg}, we set
\begin{equation}\label{gsum}
 g_R:=P_R F_R,\qquad g:=\sum_R g_R,\qquad Q_R:=\id-P_R.
\end{equation}
Then $|g|\le G$. For $j\ge0$ set
\begin{equation}\label{split}
 m_j:=\lfloor 2^{j/2}\rfloor,\qquad u_{R,j}:=F_R\ind_{\{|f|\le 2^{m_j}\}},
 \qquad v_{R,j}:=F_R-u_{R,j}.
\end{equation}
Combining \eqref{gsum}, \eqref{split}, and \eqref{van} for each $s$ yields, on $E^c$,
\begin{equation}\label{spl}
 T_s F=T_s g-\sum_{R>s}T_sg_R
 +\sum_{j\ge0}T_s Q_{2^{-j}s}v_{2^{-j}s,j}
 +\sum_{j\ge0}T_s Q_{2^{-j}s}u_{2^{-j}s,j}.
\end{equation}
Indeed, for $R>s$ the original contribution is zero, so we subtract the averages introduced by $g$. For $N_s$ the same identity holds for the nonnegative function, and in an upper bound we can discard the subtracted sum.

For the maximal operators in \eqref{dymax}, the expression arising from the first term of \eqref{spl} is bounded in $L^2$ by $CM^{1/2}$ by \eqref{good} and \eqref{red2}. In the second term $\int\psi=0$ gives
\begin{equation*}
 \sum_R\sum_{s<R}\|T_sg_R\|_1
 \le\sum_R\|F_R\|_1\sum_{s<R}\|p_R*M_s\|_1
 \lesssim\sum_R\|F_R\|_1\sum_{s<R}s/R\lesssim M .
\end{equation*}
For the third term in \eqref{spl}, note that $2^{m_j}<t$, $t>1$, implies $2^{j/2}<1+\log_2 t$. Each point belongs to only one selected piece, so the uniform $L^1$ norms of $T_s$ and $Q_R$ yield
\begin{align}
 \sum_s\sum_{j\ge0}\|T_s Q_{2^{-j}s}v_{2^{-j}s,j}\|_1
 &\lesssim \sum_R\sum_{j\ge0}\|v_{R,j}\|_1 \notag\\
 &\le\int |F(x)|\#\{j\ge0:2^{m_j}<|f(x)|\}\dd x
 \lesssim \int\Phi_0(|f|).\label{count}
\end{align}
The same calculation applies to $N_s$. Thus the logarithmic factor in \eqref{count} arises solely from counting these scales, rather than from applying the stopping rule separately to different height ranges.

To estimate the last term in \eqref{spl} for a given $j$, let $w_s:=Q_{2^{-j}s}u_{2^{-j}s,j}$. The annular estimate \eqref{eng} and the $L^2$ contraction of $P_R$ imply
\begin{align}
 X_j^2&:=\sum_s\|T_s w_s\|_2^2
 \lesssim\big(2^{-j}+(1+m_j)2^{-dj}\big) M\lesssim 2^{-j}M,\label{xj}\\
 Y_j^2&:=\sum_s\|w_s\|_2^2\le4\sum_R\|u_{R,j}\|_2^2\le4\cdot2^{m_j}M.\label{yj}
\end{align}
The bound \eqref{xj} also holds for $N_s$. We use \eqref{vary} with $L_0:=4(m_j+j+1)$. The factor $2^{m_j}$ in \eqref{yj} affects only the exponentially decaying term in \eqref{vary}. Thus
\begin{align*}
 \left\|\sup_{a\le b}\left|\sum_{a\le s\le b}T_sw_s\right|\right\|_2
 &\lesssim\big(\sqrt{m_j+j+1}\,2^{-j/2}+2^{-L_0/4}2^{m_j/2}\big)M^{1/2}\\
 &\lesssim 2^{-j/4}M^{1/2}.
\end{align*}
For $N_s$, the square sum in \eqref{xj} bounds $\|\sup_s|N_sw_s|\|_2$ by $C2^{-j/2}M^{1/2}$. Both bounds are summable in $j$.

Taking the indicated suprema in \eqref{spl}, we have on $E^c$ a sum of two nonnegative majorants. The first has squared $L^2$ norm at most $C\|f\|_1$, including the contribution from $f_0$. The second has $L^1$ norm at most $C\int\Phi_0(|f|)$. Since $|E|\lesssim M$, Chebyshev's inequality gives the desired bound for the two dyadic maximal expressions at any fixed positive level, uniformly in both finite restrictions.

For finitely many output radii the partial sums of the inputs converge in $L^1$, as do their convolutions. We pass to an almost everywhere convergent subsequence and use Fatou's lemma. Increasing the output interval to all dyadic radii, we invoke \eqref{red2}. This proves \eqref{mod} at level one for bounded compactly supported inputs. Applying it to $f/\lambda$ gives the stated level.

If the right side of \eqref{mod} is finite, then $f\in L^1$ since $\Phi_0(t)\ge t$. We approximate $f$ by spatial and amplitude truncations $f_k$, with $|f_k|\le|f|$ and $f_k\to f$ in $L^1$. Convolutions with each fixed annular truncation and each disk are continuous on $L^1$. A common subsequence for rational radii and Fatou's lemma yield the bound with rational radii. By Fubini, for almost every $x$ the function $w\mapsto f(x(w,0)^{-1})$ is integrable on every bounded disk. Absolute continuity of the integrals then permits all real radii. This proves \eqref{mod} in general.

For the principal value, the tail $|w|\ge1$ is absolutely convergent almost everywhere for $f\in L^1(\HH)$. Indeed, for any compact $K\subset\HH$, with $\pi$ the horizontal projection, we have
\begin{equation*}
 \int_K\int_{|w|\ge1}|f(x(w,0)^{-1})|\,|w|^{-d}\dd w\dd x
 \le|\pi K|\,\|f\|_1 ,
\end{equation*}
since for fixed $y$ the condition $y(w,0)\in K$ restricts $w$ to a translate of $\pi K$. At the origin the limit as $a\downarrow0$ of the supremum in \eqref{star} restricted to $N<a$ vanishes for every smooth compactly supported $g$ by angular cancellation. For $f$ this oscillation is bounded by $A_*(f-g)$. For each $\lambda>0$ we can make $\int\Phi_0(|f-g|/\lambda)$ arbitrarily small. Indeed $\Phi_0(2t)\lesssim\Phi_0(t)$ permits truncation by dominated convergence. Mollification of the bounded truncation then gives the assertion since $\Phi_0(t)/t$ is bounded on bounded intervals. By \eqref{mod} the oscillation is zero almost everywhere.

Finally, on a compact set of output points and for $r\le1$, the function appearing in \eqref{diff} may be restricted to a larger compact set. For continuous $g$ the limit is zero. The limsup for $f$ is bounded by $\A(f-g)+|f-g|$. Using \eqref{mod} and Chebyshev's inequality for the same approximations, followed by exhaustion of $\HH$ by compact sets, we conclude \eqref{diff}.
\end{proof}

It remains to establish the upper bound in \eqref{best}. For $\|f\|_\infty\le B_0$, we use \eqref{mod} at level one. The integral is at most $\log\log(\e^\e+B_0)\|f\|_1$. Since $|Af|\le A_*f$ almost everywhere, this and Section~\ref{cone} prove \eqref{best} for all the operators in Theorem~\ref{lower}, since the dyadic disk maximal operator is bounded above by $\A$.

\section{The analytic family and its truncations}\label{fam}
The Hardy space problem requires two distinct limiting procedures. The power of the central variable is a distribution even away from the group identity, while the radial integration in the horizontal variable has a logarithmic singularity at the identity. We specify the two limiting procedures in \eqref{ag} and then establish the convergence needed for finite sums of annuli.

\subsection{The principal value at the identity}\label{pv}
To identify the principal value of the analytic family, we first specify the continuation of the central distribution and then examine the horizontal radial cutoff. For $z\ne0$ let $\Phi(z,t)=\chi(t/|z|^2)$, extended by zero near the punctured central axis. This is a smooth degree-zero homogeneous function off the identity. The cutoff of Geller and Stein \cite[p.~3]{GS84} is of precisely this form, with $\chi$ equal to one near zero, vanishing outside a compact interval, and $0\le\chi\le1$. The last restriction is unnecessary for our purposes. We use the notation
\begin{equation}\label{famp}
 F_\gamma(z,t):=\Phi(z,t)\Om(z/|z|)|z|^{-d-2\gamma},
 \qquad \rho(z,t):=(|z|^4+t^2)^{1/4}.
\end{equation}
For $h\in C_c^\infty(\R)$, integration by parts on $\operatorname{Re}\gamma>0$ gives
\begin{equation}\label{gpow}
 \scal{g_\gamma}{h}
 =-\frac1{2\Gamma(1+\gamma/2)}
    \int_\R |v|^{\gamma-1}v h'(v)\dd v,\qquad \operatorname{Re}\gamma>-1 .
\end{equation}
The right side is holomorphic in the indicated half-plane and at zero equals
$-\frac12\int\sgn(v)h'(v)\dd v=h(0)$. More generally, Taylor expansion of $h(v)+h(-v)$ at zero shows that the unnormalized power has simple poles at $-2k$, $k\ge0$, with residues $2\delta_0^{(2k)}/(2k)!$. The reciprocal gamma factor cancels them, giving $g_{-2k}=(-1)^k k!\,\delta_0^{(2k)}/(2k)!$. For $\tau\ne0$, \eqref{gpow} means precisely
\begin{equation}\label{fin}
 \Gamma(i\tau/2)\scal{g_{i\tau}}h
 =\lim_{\epsilon\downarrow0}
 \left(\int_{|v|>\epsilon}|v|^{i\tau-1}h(v)\dd v+
             \frac{2\epsilon^{i\tau}}{i\tau}h(0)\right).
\end{equation}
The boundary term cannot be omitted when $h(0)\ne0$.

For $f\in C_c^\infty(\HH)$ put
$U_f(r,v):=\int_{\ang}\Om(\omega)f(r\omega,r^2v)\dd\omega$. The full distribution in \eqref{ag} is given by
\begin{equation}\label{same}
 \scal{K^\gamma}f
 =\int_0^\infty\scal{g_\gamma}{\chi(\cdot)U_f(r,\cdot)}\,\frac{\dd r}{r}.
\end{equation}
Indeed, for every compact interval $I$ and integer $k\ge0$,
$\|U_f(r,\cdot)\|_{C^k(I)}\lesssim_{f,I,k}r$ for $r\le1$. This follows by subtracting $f(o)$ using angular cancellation; each derivative in $v$ contributes a factor $r^2$. Also $U_f$ vanishes for large $r$. The orders and seminorm bounds of $g_\gamma$ on a fixed compact support are locally uniform in $\gamma$, by the Taylor expansion just used. Thus \eqref{same} defines an entire family. For $\operatorname{Re}\gamma>0$ the substitution $z=r\omega$, $t=r^2v$ gives \eqref{same} with a horizontal principal value, since
$r^{d-1}r^2 r^{-d-2\gamma}r^{2\gamma-2}=r^{-1}$.

The representation \eqref{same} agrees with the analytic family described by Geller and Stein \cite[Appendix~A.1]{GS84}: for $\operatorname{Re}\gamma>0$ their homogeneous radial principal value and our horizontal radial principal value both yield \eqref{same}. In fact, replacing $|z|>\epsilon$ by $\rho>\epsilon$ changes the pairing by
\[
 \left\langle g_\gamma,\chi(v)\int_{(1+v^2)^{-1/4}}^1 U_f(\epsilon s,v)\,\frac{\dd s}{s}\right\rangle .
\]
The test function here is $O_f(\epsilon)$ in every fixed $C^k$ seminorm on the support of $\chi$ by the preceding angular cancellation estimate. The difference tends to zero locally uniformly in $\gamma$. Uniqueness of analytic continuation establishes equality throughout the plane, with no multiple of $\delta_o$ added. In particular this replacement of radial cutoffs does not change the central finite part \eqref{fin}; simply omitting $|t|\le\epsilon$ would not define that finite part.

\subsection{Uniform bounds for finite annular sums}\label{int}
We now establish the uniform $L^2$ bounds and convergence of finite annular sums needed in the Hardy space proof. The cutoff in the ratio $t/|z|^2$ can be changed away from zero. For two smooth compactly supported cutoffs equal to one near zero, the difference of the kernels at $i\tau$ is, off $o$ and for $\tau\ne0$,
\begin{equation*}
 \frac{\Om(z/|z|)|t|^{i\tau-1}}{\Gamma(i\tau/2)|z|^{d+2i\tau}}\,
                 (\chi_1-\chi_2)(t/|z|^2).
\end{equation*}
It is smooth there, supported where $|t|\sim|z|^2$, and homogeneous of degree $-D$. By angular cancellation, \eqref{same} identifies its ordinary principal value. At $\tau=0$ the difference vanishes. This comparison concerns two compact cutoffs; it does not concern the uncut tensor product in \cite[Lemma~2.4]{GS84}.

For $\tau\in\R$, we use the central distribution and convolution operator
\begin{equation}\label{cent}
 D_\tau:=g_{i\tau},\qquad S_\tau f:=D_\tau*_t f,
\end{equation}
where $*_t$ denotes convolution in the center. For the convention $\widehat h(\xi):=\int\e^{-it\xi}h(t)\dd t$ we have
\begin{equation}\label{mult}
 \widehat D_\tau(\xi)=
 \frac{2^{i\tau}\sqrt\pi}{\Gamma((1-i\tau)/2)}|\xi|^{-i\tau}.
\end{equation}
Indeed, for $0<\operatorname{Re}\gamma<1$, inserting $\e^{-\epsilon|t|}$ in the integral gives
$\Gamma(\gamma)((\epsilon+i\xi)^{-\gamma}+(\epsilon-i\xi)^{-\gamma})/\Gamma(\gamma/2)$.
Local integrability at zero permits the distributional limit as $\epsilon\downarrow0$. The reflection and duplication formulas yield \eqref{mult} with $i\tau$ replaced by $\gamma$, and continuation across $\operatorname{Re}\gamma=0$ proves the assertion. Thus $S_\tau$ is bounded on $L^2$. Off zero, $|D_\tau^{(k)}(t)|\le C_{\tau,k}|t|^{-1-k}$. The one-dimensional Calder\'on--Zygmund theorem (Stein \cite[Chapter~II]{St70}) and integration over $z$ give
\begin{equation}\label{sw}
 |\{|S_\tau F|>\lambda\}|\lesssim_\tau \lambda^{-1}\|F\|_1 .
\end{equation}

Using $\eta$ from Section~\ref{red}, define
\begin{equation}\label{kr}
 l_r(z):=\eta(z/r)\Om(z/|z|)|z|^{-d-2i\tau},\quad
 M_r^\tau:=l_r\otimes\delta_0,\quad
 K_r(z,t):=l_r(z)D_\tau(t)\chi(t/|z|^2).
\end{equation}
For every finite dyadic interval $\I=[a,b]\cap\D$, telescoping gives
\begin{equation}\label{tel}
 \sum_{r\in\I}K_r
 =(\varphi(z/b)-\varphi(2z/a))K^{i\tau},\qquad
 \left\|f*\sum_{r\in\I}K_r\right\|_2\lesssim_\tau\|f\|_2 .
\end{equation}
For the original choice of $\chi$, Geller and Stein \cite[pp.~5--6, proof of Theorem~1.1]{GS84} prove an $L^2$ bound for the kernel $K_1^{i\tau}=(1-\varphi(z))K^{i\tau}$ in their notation. Their $\varphi$ can be any smooth compactly supported radial cutoff equal to one near zero, in particular the one in Section~\ref{red}. The unitary map $f\mapsto r^{D/2}f\circ\dil_r$ conjugates convolution with $(1-\varphi(z/r))K^{i\tau}$ to convolution with $(1-\varphi(z))K^{i\tau}$, by homogeneity of degree $-D$. The difference of two such operators satisfies \eqref{tel}. For a different $\chi$, each annular difference is the dilation of a smooth compactly supported density with integral zero. We may apply Lemma~\ref{max} with zero horizontal part. This proves \eqref{tel} in full generality.

As $a\downarrow0$ and $b\uparrow\infty$, the sums converge strongly on $L^2$ to $A^{i\tau}$. To verify strong convergence, we first consider $f\in C_c^\infty$. For $r\le1$, \eqref{same} applied to $y\mapsto f(xy^{-1})$ with the annular factor gives a uniform bound $C_{f,\tau}r$ by angular cancellation and \eqref{gpow}; the convolution is supported in a fixed compact set. For $r\ge1$, the central multiplier of $D_\tau(t)\chi(t/|z|^2)$ is bounded uniformly in $z\ne0$ by \eqref{mult} and the dilation invariance of the $L^1$ norm of the Fourier transform of the cutoff. The shifts $B(z,u)$ act isometrically on $L^2_t$. Minkowski's inequality and Euclidean convolution in $z$ now give
\begin{equation*}
 \|f*K_r\|_2\lesssim_\tau\|l_r\|_{L^2_z}\|f\|_{L^1_zL^2_t}
 \lesssim_\tau r^{-d/2}\|f\|_{L^1_zL^2_t}.
\end{equation*}
These bounds are summable. The limit is \eqref{same} by the partition of unity, and density with \eqref{tel} proves strong convergence. The bounds in \eqref{sw} and \eqref{tel} grow at most exponentially in $|\tau|$, by Stirling's formula and the bounds in Geller and Stein \cite[pp.~5--6]{GS84}.

\section{The Hardy space estimate on the imaginary axis}\label{atom}
At $\tau=0$ the Hardy space estimate was proved by Grafakos \cite{G91}. We prove \eqref{weakh} for the finite intervals in \eqref{tel}, uniformly in the interval, and in particular for $\tau\ne0$. The horizontal measure $M_r^\tau$ in \eqref{kr} is the dilation of $M_1^\tau$ multiplied by $r^{-2i\tau}$. Its size and support are unchanged by this phase. The central part has long tails when separated from the cutoff. We treat these two features in turn. All implicit constants in this section may depend on $\tau$.

\subsection{Assigning scales to atoms}\label{pack}
We first construct an exceptional set and a packing estimate for atoms, analogous to those for functions in Section~\ref{stop} but preserving cancellation of each atom. Consider a finite sum $f=\sum_Q\lambda_Q a_Q$ with $\lambda_Q\ge0$, absorbing phases in the atoms. We allow repeated balls. Write $Q=x_Q\B_{\rho_Q}$, $\Lambda:=\sum_Q\lambda_Q$, and round each $\rho_Q$ up to a dyadic number, with the size bound increased by a fixed factor. We adapt the stopping argument of Grafakos \cite[Sections~2--4]{G91}. Assigning scales to whole atoms preserves their cancellation.

For $\alpha>0$ and a sufficiently large fixed $C$, put
\begin{equation*}
 W:=\sum_Q\lambda_Q\ind_{CQ}/|Q|,\qquad \mathcal O:=\{W>\alpha\}.
\end{equation*}
We call $Q$ bad if $Q\subset\mathcal O$, and good otherwise; $g$ denotes the sum over good balls. Then
\begin{equation}\label{gdat}
 |\mathcal O|\lesssim\Lambda/\alpha,\qquad
 \|g\|_\infty\lesssim\alpha,\qquad \|g\|_2^2\lesssim\alpha\Lambda .
\end{equation}
The first inequality in \eqref{gdat} follows by integration. If any good ball contains $x$, let $Q_0$ be one of minimum radius among them and choose $y\in Q_0\setminus\mathcal O$. For every good $Q$ containing $x$ we have $y\in CQ$ by the group law. Hence $|g(x)|\lesssim W(y)\le\alpha$, proving the other assertions. The uniform $L^2$ bound in \eqref{tel} controls the contribution of $g$.

For the bad balls we adapt the descending selection of Section~\ref{stop} to the atoms and the boxes $P(x;a,r)$ in \eqref{box}. At step $r$, while some $P(x;a,r)$, $a\in\D$, $a\le r$, contains centers of unassigned bad balls of radii at most $a$ with sum of coefficients greater than $\alpha ar^{d+1}$, we assign all such balls in that box the value $R_Q:=2r$ and include in $E$ the box $x\{(z,t):|z|\le Cr,\ |t|\le Car\}$. When no such box remains, we assign $R_Q:=2r$ to all remaining bad balls of radius $r$ and include their fixed dilates in $E$. The selection begins at a radius exceeding all atom radii and sufficiently large that the test fails at every larger scale, by the total mass and the minimum atom radius. Finiteness of the family guarantees termination.

The measure of each selected box is at most $C/\alpha$ times the sum of the corresponding coefficients. The dilates of bad balls lie in $\{\M\ind_{\mathcal O}>c\}$ for a fixed $c>0$, since a centered ball of comparable radius contains the original ball at every point of its dilation. Thus $|E|\lesssim\Lambda/\alpha$ by \eqref{gdat}. We have $R_Q\ge2\rho_Q$, and at the end of step $r$ the unassigned balls have $R_Q\le r$. In particular,
\begin{align}
 \sum_{\substack{R_Q\le r,\ \rho_Q\le a\\ x_Q\in P(x;a,r)}}\lambda_Q
 &\le\alpha ar^{d+1}\qquad(a\le r,\ a,r\in\D),\label{pk}\\
 x_Q\{(z,t):|z|\le C_1 R_Q,\ |t|\le C_1\rho_QR_Q\}&\subset E .\label{ex}
\end{align}
For \eqref{ex}, $C_1$ can be fixed in advance by taking $C$ large. Indeed the change of center contributes at most $2a C_1 R_Q$ to the central coordinate. For the last assignment at each step, $R_Q=2\rho_Q$. As before, enlarging both parameters by a fixed dyadic factor permits fixed enlargements in \eqref{pk}.

\subsection{Pairing the horizontal annuli}\label{pairs}
The next estimate uses cancellation of each individual atom. It is uniform in the ratio of the atom radius to its assigned scale, which may be arbitrarily small. All sums over $Q$ below are over bad balls.

\begin{lemma}\label{atL}
For a finite set $\I\subset\D$ and $\sigma=2^{-j}$, $j=0,1,\ldots$, one has
\begin{equation}\label{atE}
 \left\|\sum_{r\in\I}\sum_{R_Q=\sigma r}\lambda_Q a_Q*M_r^\tau\right\|_2^2
 \lesssim \alpha\sigma\Lambda .
\end{equation}
\end{lemma}

\begin{proof}
Upon expanding the square in \eqref{atE}, we consider a pair of radii with larger radius $r$ and apply $\dil_{1/r}$, pushing forward the atom densities as measures. The new radii are $1$ and $h\le1$. The centers and atom radii are dilated, the coefficients are unchanged, and the atom densities are rescaled to preserve their $L^1$ norms. The parameter in \eqref{pk} becomes $r^D\alpha$, the pairing acquires a factor $r^{-D}$ on returning to the original scale, and both horizontal factors acquire a common phase of modulus one. These factors cancel in the estimate. We therefore work at scale one and write $\alpha$ for the rescaled parameter. For the atom $a_Q$ at the larger radius, we translate its center to $o$ and let $\rho:=\rho_Q\le\sigma/2$. We write $x_{Q'}=(w,v)$ and $\rho':=\rho_{Q'}$ on the other side. With $H_{h,1}:=M_h^\tau*\widetilde M_1^\tau$ the pairing is
\begin{equation}\label{ip}
 \scal{a_{Q'}*M_h^\tau}{a_Q*M_1^\tau}=\scal{a_{Q'}*H_{h,1}}{a_Q}.
\end{equation}
Bounds \eqref{hs}--\eqref{sep} apply with constants polynomial in $1+|\tau|$, since only finitely many derivatives of the unit annular amplitude are used.

\emph{Equal radii.} By symmetry it is enough to consider pairs with $\rho'\le\rho$ when $h=1$, at the expense of a factor two. We use
\begin{equation}\label{ainf}
 \|a_Q*M_1^\tau\|_\infty\lesssim\rho^{-1}.
\end{equation}
For small $\rho$ a nonzero output requires $|z|\sim1$. The conditions $|u|\le\rho$ and $|t+B(z,u)|\le\rho^2$ cut out a slab of volume $O(\rho^{d+1})$ because the functional has norm $2|z|$. Multiplication by the atom bound $C\rho^{-D}$ yields \eqref{ainf}. For $\rho$ bounded below the estimate follows directly.

For dyadic $\rho\le u\lesssim1$, the packing bound gives
\begin{equation}\label{abal}
 \sum_{\substack{R_{Q'}=\sigma,\ \rho'\le\rho\\ |w|+|v|\le Cu}}\lambda_{Q'}
 \lesssim\alpha u\,\max(u,\sigma)^d .
\end{equation}
Indeed, we use horizontal width comparable to $u$ and outer parameter $r'\sim\max(u,\sigma)$, rounded up to dyadic values. The central interval is partitioned into $O(1+1/r')$ intervals of length $O(ur')$ and apply \eqref{pk}. If $|w|+|v|\le C\rho$, we use \eqref{ainf} and $\|a_{Q'}*M_1^\tau\|_1\lesssim1$. The sum of the absolute pairings weighted by $\lambda_{Q'}$ is $O(\alpha\sigma^d)$.

On each remaining layer $|w|+|v|\sim u\gg\rho$, we exploit $\int a_Q=0$ in \eqref{ip}. On the support in \eqref{hs}, $|\nabla H_{1,1}(z,t)|\lesssim(|z|+|t|)^{-2}$ by \eqref{hd}. On bounded sets the central changes due to translating either atom are $O(\rho)$, so the pairing is $O(\rho/u^2)$. Only bounded $u$ can occur. Summing \eqref{abal} over dyadic layers gives
\begin{equation*}
 C\alpha\sum_{\rho\lesssim u\lesssim1}\frac{\rho}{u}\max(u,\sigma)^d
 \lesssim\alpha(\sigma^d+\rho)\lesssim\alpha\sigma .
\end{equation*}
In the part $u\ge\sigma$ this uses $d>1$. Multiplication by $\lambda_Q$ and summation prove the bound for the sum of the squares at individual radii. Cauchy--Schwarz over the radii now treats $h=1/2,1/4$ as well.

\emph{Separated radii.} Suppose $h\le1/8$. Then $R_{Q'}=\sigma h$ and $\rho'\le\sigma h/2$. Another consequence of \eqref{pk} is
\begin{equation}\label{slab}
 \sum_{\substack{R_{Q'}\le u\\ |w|\le C,\ |v|\le Cu}}\lambda_{Q'}
 \lesssim\alpha u \qquad (u\in\D,\ 0<u\le1).
\end{equation}
We cover the horizontal projection by $O(u^{-d})$ balls of radius $u$. Above each, passing to coordinates based at its center changes the vertical coordinate by $O(u)$, by \eqref{law}. Thus $O(u^{-1})$ intervals of height $u^2$ suffice there. The total coefficient of the atoms in each resulting ball is at most $\alpha u^D$ by \eqref{pk} with $a=r=u$.

If $\rho<h$, a nonzero pairing requires $|w|\lesssim1$ and $|v|\lesssim h$. Cancellation of both atoms permits the subtraction of the value at the center in each variable of $H_{h,1}(y^{-1}x)$. In the coordinates $x\in\B_\rho$, $y=x_{Q'}y'$ with $y'\in\B_{\rho'}$, each mixed derivative involves bounded coefficients times first and second derivatives of $H_{h,1}$. By \eqref{sep} the double difference is $O(\rho\rho'h^{-3})=O(\rho\sigma h^{-2})$. The packing estimate \eqref{slab} at $u=h$ bounds the sum over these radii by
\begin{equation*}
 C\alpha\sigma\sum_{\rho<h\le1/8}\rho/h\lesssim\alpha\sigma .
\end{equation*}

If $h\le\rho$, only the cancellation of $a_{Q'}$ is needed. By \eqref{sep},
$|a_{Q'}*H_{h,1}|\lesssim\rho'h^{-2}\lesssim\sigma/h$ on $Q$. Its support there satisfies
\begin{equation}\label{band}
 |z-w|\ge c,\qquad |t-v-B(w,z)|\le Ch .
\end{equation}
Indeed $|z-w|\ge1/2-2h-\rho'\ge3/16$ and the shift from $y'$ in the central coordinate is $O(h)$. The fraction of $Q$ in \eqref{band} is $O(h/\rho)$. When $\rho<c/2$, $|w|\ge c/2$ and we slice in the horizontal direction normal to $B(w,\cdot)$ for fixed $t$. When $\rho\ge c/2$, slicing in $t$ yields $O(h/\rho^2)=O(h/\rho)$. Thus each pairing is $O(\sigma/\rho)$. All contributing centers satisfy $|w|\lesssim1$, $|v|\lesssim\rho$, and $R_{Q'}\le\rho$. Since $R_{Q'}$ determines $h$, one application of \eqref{slab} at $u=\rho$ covers all $h\le\rho$ together. This gives $O(\alpha\sigma)$. Multiplying by $\lambda_Q$ and summing completes the proof.
\end{proof}

\subsection{The central tail and the endpoint}\label{endp}
We return to the annular kernel $K_r$ in \eqref{kr}. Removing its central cutoff makes the large annuli amenable to Lemma~\ref{atL}, but introduces a tail that is generally only weakly integrable. We separate the central mass of each atom after horizontal convolution and sum the corresponding inputs before applying \eqref{sw}.

\begin{proof}[Proof of Theorem~\ref{axis}]
Let $\I$ be the interval in \eqref{tel}. By \eqref{gdat} and \eqref{tel}, the good part satisfies the desired distribution estimate. For each bad atom we initially work in coordinates centered at $x_Q$, with $\rho:=\rho_Q$ and $R:=R_Q$. We replace $\chi(t/|z|^2)$ in $K_r$ from \eqref{kr} by $\chi(t/r^2)$. The difference $U_r$ is a smooth density supported in $|z|\lesssim r$, $|t|\lesssim r^2$, since the cutoffs agree for $|t|\ll r^2$ on $\supp l_r$. Its dilation to unit scale has bounded derivatives. For $r<\rho$ its convolution with the atom is supported in \eqref{ex} after translation back. For $r\ge\rho$ cancellation permits subtraction of $U_r(x)$ from $U_r(y^{-1}x)$ in the atom integral. The translation estimate for a smooth density gives
$\|a_Q*U_r\|_1\lesssim\rho/r$, summable over these radii.

It remains to consider $F_r*_t D_{\tau,r}$, where
\begin{equation*}
 F_r:=a_Q*M_r^\tau,\qquad D_{\tau,r}(t):=D_\tau(t)\chi(t/r^2),\qquad
 m_r(z):=\int_\R F_r(z,t)\dd t .
\end{equation*}
For $r\ge\rho$, direct use of \eqref{law} gives
\begin{equation}\label{mom}
 \|F_r\|_1\lesssim1,\qquad
 \supp F_r\subset\{|z|\le Cr,\ |t|\le C\rho r\},\qquad
 \|m_r\|_{L^1_z}\lesssim\rho/r .
\end{equation}
For the last bound in \eqref{mom}, integration in $t$ yields
$m_r=(\int a_Q(\cdot,t)\dd t)*_{\R^d} l_r$. The first factor has integral zero and is supported in $|z|\le\rho$, and $\|\nabla l_r\|_1\lesssim r^{-1}$.

\emph{Radii below the assigned scale.} If $r<\rho$, the support is again in \eqref{ex}. For $\rho\le r<R$, outside the translated exceptional set we need only consider $|t|>C_1\rho R$, and the output vanishes unless $|t|\le Cr^2$. For sufficiently large $C_1$, the bound \eqref{mom} places the central support of $F_r$ inside $|t|\le C_1\rho R/2$. Since $|D'_{\tau,r}(t)|\lesssim |t|^{-2}$ off zero, subtraction of $m_r(z)D_{\tau,r}(t)$ leaves an error with $L^1$ norm there bounded by
\begin{equation*}
 C\iint |v F_r(z,v)|\dd z\dd v
          \int_{|t|>C_1\rho R}|t|^{-2}\dd t\lesssim r/R .
\end{equation*}
The subtracted term itself has $L^1$ norm on that region bounded by
\begin{equation*}
 C\frac{\rho}{r}\log^+\!\left(\frac{Cr^2}{\rho R}\right)
 \lesssim \frac{\rho}{r}(1+\log(r/\rho)),
\end{equation*}
where $\log^+u:=\max(0,\log u)$. The sums of these two bounds over $\rho\le r<R$ are bounded independently of $\rho$ and $R$. After restoring centers and coefficients we obtain an $L^1(E^c)$ bound $C\Lambda$.

\emph{Radii at or above the assigned scale.} For $r\ge R$ we first consider convolution with the full distribution $D_\tau$ in \eqref{cent}. With centers restored, this contribution is
\begin{equation*}
 S_\tau\left(\sum_{j\ge0}\sum_{r\in\I}
          \sum_{R_Q=2^{-j}r}\lambda_Q a_Q*M_r^\tau\right).
\end{equation*}
Applying Lemma~\ref{atL} in the form \eqref{atE} and using \eqref{mult}, we see that its $L^2$ norm is at most
$C(\alpha\Lambda)^{1/2}\sum_{j\ge0}2^{-j/2}$.

To remove the excess tail let $V_r(t):=D_\tau(t)(1-\chi(t/r^2))$. Let $\zeta\in C_c^\infty(\R)$ have integral one, and write $\zeta_b(t):=b^{-1}\zeta(t/b)$. The following two estimates control the difference between the truncated and full central convolutions:
\begin{equation}\label{vt}
 \|V'_r\|_1\lesssim r^{-2},\qquad
 \|V_r-D_\tau*_t\zeta_{r^2}\|_1\lesssim1.
\end{equation}
By homogeneity it suffices to establish \eqref{vt} for $r=1$. The derivative bound follows from the cutoff near zero and decay of $D_\tau'$ at infinity. In the second bound the two terms are smooth on compact intervals. For large $|t|$ their difference is $O(|t|^{-2})$ by $\int\zeta=1$ and the derivative bound. In the coordinates centered at the atom, \eqref{mom} and \eqref{vt} imply
\begin{align*}
 \|F_r*_t V_r-m_rV_r\|_1
 &\le\|V'_r\|_1\iint |tF_r(z,t)|\dd z\dd t\lesssim\rho/r,\\
 \|m_rV_r-S_\tau(m_r\zeta_{r^2})\|_1&\lesssim\rho/r .
\end{align*}
Here products of a function of $z$ and one of $t$ denote tensor products. The central convolution commutes with all left translations, and $\|m_r\zeta_{r^2}\|_1\lesssim\rho/r$ by \eqref{mom}. Thus the entire excess tail can be written as $S_\tau H+H'$ with
\begin{equation*}
 \|H\|_1+\|H'\|_1\lesssim
 \sum_Q\lambda_Q\sum_{r\ge R_Q}\rho_Q/r\lesssim\Lambda .
\end{equation*}
A single application of \eqref{sw} to $H$ controls the nonintegrable part of the tail. Combining this bound, Chebyshev's inequality for the integrable errors and the square integrable terms, and the measure of $E$ gives
\begin{equation}\label{fat}
 \left|\left\{\left|f*\sum_{r\in\I}K_r\right|>\alpha\right\}\right|
 \lesssim \Lambda/\alpha .
\end{equation}
Only finitely many derivatives of the unit annular amplitudes occur. Their bounds are polynomial in $1+|\tau|$. The constants from \eqref{gpow}, \eqref{mult}, \eqref{sw}, and \eqref{tel} have at most exponential growth, as do the constants in \eqref{fat}.

\emph{Passage to $H^1$.} Strong convergence following \eqref{tel}, together with a subsequence argument, yields \eqref{fat} for $A^{i\tau}$ on finite sums. To pass to the full atomic norm, let $f\in H^1\cap L^2$ have any atomic representation convergent in $L^1$ with $\sum_Q\lambda_Q=\Lambda<\infty$. For each $\epsilon>0$ the series for $f*p_\epsilon$ converges in $L^2$, since $\|a_Q*p_\epsilon\|_2\le\|p_\epsilon\|_2$. Each summand without its coefficient has integral zero, is supported in $x_Q\B_{C\max(\rho_Q,\epsilon)}$, and satisfies
\begin{equation*}
 \|a_Q*p_\epsilon\|_\infty\lesssim\min(\rho_Q^{-D},\epsilon^{-D}).
\end{equation*}
It is therefore a fixed constant times an atom. The finite estimate applies to partial sums, and passage to the $L^2$ limit along a subsequence proves the bound for $f*p_\epsilon$. Since $f*p_\epsilon\to f$ in $L^2$, letting $\epsilon\downarrow0$ by the same subsequence argument yields the bound for $f$. Taking the infimum over all representations gives \eqref{weakh} on $H^1\cap L^2$. Finite atomic sums are dense by the definition of $H^1$. For completeness of $\wt$, any Cauchy sequence admits a subsequence whose consecutive differences have quasi-norm at most $2^{-2k}$. The sets on which these differences exceed $2^{-k}$ in modulus have summable measures. The subsequence therefore converges almost everywhere, and Fatou's lemma applied to differences gives convergence of the full sequence in $\wt$. This proves the extension without identifying the finite atomic norm with the full norm.

For the negative assertion suppose $\tau\ne0$ and $\Om\not\equiv0$. On an open cone where $|\Om|$ is bounded below, for $r=|z|$ large and $0<t<c_\tau r^{-d}$ we have $\chi(t/r^2)=1$ and
$|K^{i\tau}(z,t)|\gtrsim_\tau r^{-d}/t>1$ if $c_\tau$ is small. This set has infinite measure because $\int^\infty r^{d-1}r^{-d}\dd r=\infty$. We now test the operator on the normalized indicators $|\B_\epsilon|^{-1}\ind_{\B_\epsilon}$, each of $L^1$ norm one. At every point off the singular set the convolution tends to the ordinary kernel value, since for sufficiently small $\epsilon$ it samples only a smooth neighborhood of that point. Fatou's lemma on the above level set contradicts even the restricted weak $(1,1)$ estimate. At $\tau=0$ the negative assertion follows from Theorem~\ref{lower}.
\end{proof}

To extend the estimate from the kernels in \eqref{ag} to general homogeneous amplitudes, it suffices to compare their angular traces at $t=0$. Evenness in the central variable is unnecessary on the imaginary axis.

\begin{corollary}\label{amp}
Let $H\in C^\infty(\HH\setminus\{o\})$ be homogeneous of degree zero, with
\[\int_{\ang}H(r\omega,t)\dd\omega=0\qquad(r>0,\ t\in\R).\]
Define
\[
 K_H^{i\tau}:=\pv[g_{i\tau}(t)H(z,t)\rho(z,t)^{-d-2i\tau}],
 \qquad A_H^{i\tau} f:=f*K_H^{i\tau}.
\]
Then $A_H^{i\tau}:H^1(\HH)\to\wt(\HH)$ for every real $\tau$, with norm at most $C\exp(c|\tau|)$ for constants depending on $H$ and $n$. It is of weak type $(1,1)$ if and only if $H(\omega,0)\equiv0$; the same equivalence holds for restricted weak type $(1,1)$.
\end{corollary}

\begin{proof}
Let $\Om(\omega)=H(\omega,0)$ and let $K^\gamma$ be the family in \eqref{ag}, with an even cutoff. With $F_\gamma$ as in \eqref{famp}, the difference is the principal value of
\begin{equation}\label{rem}
 R_\tau(z,t)=\frac{|t|^{i\tau-1}}{\Gamma(i\tau/2)}
  \big[H(z,t)\rho(z,t)^{-d-2i\tau}-F_{i\tau}(z,t)\big],
 \qquad t\ne0,
\end{equation}
when $\tau\ne0$, and is zero at $\tau=0$. The latter follows from $g_0=\delta_0$ and equality of the angular traces. On $\rho\sim1$ the bracket is smooth, vanishes to first order on $t=0$, and its derivatives of each fixed order are bounded by a polynomial in $1+|\tau|$. The distributional product agrees with the locally integrable function above off $o$: this follows from the finite part \eqref{fin}, whose boundary term vanishes. Since the bracket for complex $\gamma$ has the same first-order vanishing, its product with $g_\gamma$ is locally integrable off $o$ for $\operatorname{Re}\gamma>-1$. Integrating on homogeneous annuli with a test function after subtracting its value at $o$ gives analytic continuation in this half-plane by angular cancellation. Thus $K_H^{i\tau}=K^{i\tau}+\pv R_\tau$ with no extra distribution at the identity.

On the unit annulus, $R_\tau$ in \eqref{rem} is bounded and $|\nabla R_\tau|\lesssim_\tau |t|^{-1}$ when $t\ne0$. It is homogeneous of degree $-D$ and has zero integral on homogeneous annuli. By Geller and Stein \cite[Proposition~2.2(a)]{GS84}, the annular translation moduli have order $1/4$ (the size exponent is $1$ and one may take $N=2$ in the derivative estimate). Their result \cite[Lemma~2.1]{GS84} then implies $L^2$ boundedness; its proof also establishes both integral H\"ormander conditions from the translation moduli. The Calder\'on--Zygmund theorem for spaces of homogeneous type gives weak type $(1,1)$ (see \cite{CW71,FS82}); the same H\"ormander condition controls the integral of the convolution of an atom off a fixed dilate of its ball, while the $L^2$ bound controls its integral on that dilate. Hence convolution with $\pv R_\tau$ maps $H^1$ to $L^1$, with constants at most exponential in $|\tau|$ by the bounds just verified and Stirling's formula. The asserted Hardy space estimate now follows from \eqref{weakh}.

If $\Om=0$, the entire kernel is the remainder, so the weak $(1,1)$ estimate holds. Conversely, if $A_H^{i\tau}$ had restricted weak type $(1,1)$ with $\Om\ne0$, subtracting the weak $(1,1)$ remainder would give restricted weak type $(1,1)$ for $A^{i\tau}$, contrary to Theorem~\ref{axis}.
\end{proof}

\phantomsection
\pdfbookmark[1]{Acknowledgements}{acks}
\section*{Acknowledgements}
\noindent S.-C. Mao is supported by the China Postdoctoral Science
Foundation (Grant No.~2026M793367).  Y.~Zhang is supported by the European Research Council under the European Union's Horizon 2020 research and innovation programme (grant agreement No.~945655, GEOSUB).

\bigskip
\noindent\textbf{Competing interests.}
The authors declare no competing interests.

\bigskip
\noindent\textbf{Data availability.}
No datasets were generated or analyzed in this study.

\bigskip
\noindent\textbf{AI declaration.}
The authors used AI tools to assist with the preliminary investigation and manuscript revision.

\phantomsection
\pdfbookmark[1]{References}{refs}

\bigskip\bigskip
\noindent{Sheng-Chen Mao}\\
School of Mathematics and Statistics, Lanzhou University,\\
No.~222 Tianshui South Road, Lanzhou 730000, P.~R. China\\
\textit{Emails:} \href{mailto:maoshengchen@lzu.edu.cn}{maoshengchen@lzu.edu.cn};\quad
\href{mailto:maosci@163.com}{maosci@163.com}

\bigskip
\noindent{Ye Zhang}\\
SISSA, Via Bonomea 265, 34136 Trieste, Italy\\
\textit{Email:} \href{mailto:yezhang@sissa.it}{yezhang@sissa.it};\quad
\href{mailto:zhangye0217@gmail.com}{zhangye0217@gmail.com}

\end{document}